%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[inner=25mm,outer=25mm,top=26mm,bottom=25mm,headheight=15pt,headsep=8mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,graphicx,booktabs,array,xcolor}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta}
\usepackage{hyperref}
\definecolor{ink}{HTML}{142C42}
\definecolor{sea}{HTML}{00675D}
\definecolor{accent}{HTML}{98461F}
\definecolor{quiet}{HTML}{485D6C}
\hypersetup{
  colorlinks=true,citecolor=sea,linkcolor=sea,urlcolor=sea,
  pdfauthor={tloab},
  pdftitle={Two-Sided Bounds and a Regular-Hexagon Obstruction for Lebesgue's Universal Covering Problem},
  pdfsubject={Convex geometry and computer-assisted proofs},
  pdfkeywords={universal cover, constant width, convex geometry, certificates, Lean 4},
  bookmarksnumbered=true, bookmarksopen=false}
\makeatletter
\def\ps@paper{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\color{quiet}\footnotesize\sffamily
      Lebesgue's universal covering problem\hfill tloab\quad\textcolor{sea}{\bfseries\thepage}}%
      \vskip 3pt{\color{sea!40}\hrule height .36pt}}}%
  \let\@evenhead\@oddhead
  \def\@oddfoot{}\let\@evenfoot\@oddfoot}
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {-3ex \@plus -.6ex \@minus -.2ex}{1.35ex \@plus .2ex}%
  {\normalfont\Large\bfseries\color{ink}\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {-2.5ex \@plus -.6ex \@minus -.2ex}{1.0ex \@plus .2ex}%
  {\normalfont\large\bfseries\color{ink}\raggedright}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\cH}{\mathcal{H}}

\newcommand{\conv}{\operatorname{conv}}
\newcommand{\area}{\operatorname{area}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\Isom}{\operatorname{Isom}}
\newcommand{\code}[1]{{\small\ttfamily #1}}
\newcommand{\docdate}{1 January 2027}
\newcommand{\repository}{https://github.com/phainon-commits/lebesgue-universal-cover-499}
\newcommand{\archcommit}{8fe41eed05f99e1cd9a889c19df1cdc6c2756772}
\newcommand{\proofref}[2]{\href{\repository/blob/\archcommit/#1}{#2}}
\newcommand{\proofdir}[2]{\href{\repository/tree/\archcommit/#1}{#2}}
\newcommand{\archivepage}{\href{\repository/releases/tag/bounds-2027-01-01}{release of 1 January 2027}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\hspace{.22em}#1}}
\newcommand{\doilink}[1]{\href{https://doi.org/#1}{doi\hspace{.22em}#1}}

\input{measurements}
\begin{document}
\thispagestyle{plain}
\begin{center}
  {\footnotesize\sffamily\color{sea} CONVEX GEOMETRY \hfill \docdate\par}
  \vspace{4pt}{\color{sea}\hrule height .7pt}
  \vspace{15pt}
  {\fontsize{15.25}{19.4}\selectfont\bfseries\color{ink}
    Two-Sided Bounds and a Regular-Hexagon Obstruction\\
    for Lebesgue's Universal Covering Problem\par}
  \vspace{9pt}
  {\large tloab\par}
  \vspace{2pt}
  {\small\color{quiet} Independent Researcher\par}
\end{center}
\begin{abstract}
Let $\Lambda$ be the infimum area of a convex planar set containing a
congruent copy of every set of diameter at most one. We allow reflections.
We give computer-assisted proofs of
\[
             0.838850 < \Lambda < 0.844074162 .
\]
The upper bound comes from a rational $30{,}764$-gon. For each body
of constant width one we find a single placement satisfying every
cutting inequality. For the lower bound we refine a partition of
placement space. On selected boxes, a seventh test body improves the
area estimate in several disjoint angular sectors at once. A lossless
encoding of the additional witnesses \storageabstract{}
Every convex universal cover contained in a regular hexagon of width
one has area greater than $0.844070000045304$. Thus no cover confined
to such a hexagon can improve our upper bound by as much as
$4.162\times10^{-6}$. Separate Lean~4 proofs establish
$\Lambda<0.8440809855$ and a contact-circle cutting lemma.
\end{abstract}
\input{sec_intro}
\input{sec_upper}
\input{sec_lower}

\input{sec_hex_barrier}
\input{sec_nonhex}
\input{sec_verify}
\clearpage
\appendix
\begingroup
\small
\input{app_four}
\input{app_experiments}
\par
\endgroup
\clearpage

\input{references}
\end{document}

%% file: measurements.tex
\newcommand{\storageabstract}{reduces their compressed size by $28.7\%$
and the size of the complete lower-bound archive by $18.5\%$.}

%% file: sec_intro.tex
\section{The problem and the results}\label{sec:intro}

Lebesgue asked how little area suffices for one convex set to cover every
planar set of diameter one~\cite{Pal1920,BBG2015}. A convex set $K\subseteq\R^2$
is a \emph{universal cover} if for every $S\subseteq\R^2$ of diameter at most
one there are $O\in O(2)$ and $b\in\R^2$ with $OS+b\subseteq K$. The map may
depend on $S$. In particular, when several test sets are placed in one
cover, their images may overlap. We write
\[
 \Lambda=\inf\{\,\area(K): K\text{ is a convex universal cover}\,\}.
\]
Area means planar Lebesgue measure. The empty input imposes no condition.
The formulations with diameter one and diameter at most one agree by
scaling a nontrivial input to diameter one and contracting its image
about a point of the image, using convexity.

There are two different roles for a regular hexagon in this problem.
It can be used to find an initial placement of a body, or it can be
required to contain the final cover. The distinction becomes important
at the precision of the bounds below.

\begin{theorem}[Two-sided bounds]\label{thm:twosided}
Put $N=60\,445\,512\,758\,990\,871$. Then
\begin{equation}\label{eq:twosided}
 0.838850 < \frac{N}{2^{56}}\le\Lambda
     < 0.84407416185983639547 .
\end{equation}
The upper estimate is witnessed by a rational polygon
$K_{218}^{\mathrm{dense}}$ with $30{,}764$ sides. A second rational
universal cover $K_{218}$ has $746$ sides and area less than
$0.844074164715792$.
\end{theorem}

The interval in \eqref{eq:twosided} has length less than
$0.00522416185602$. Its endpoints have different proofs.
Section~\ref{sec:upper} places every body of constant width one
in each polygon. Section~\ref{sec:lower} uses only necessary conditions
on a universal cover, obtained from simultaneous placements of a finite
family of test bodies. Both proofs use exact arithmetic certificates.

\newpage
\begin{theorem}[Formalized upper bounds and a cutting lemma]\label{thm:lean}
The following statements have proofs in Lean~4.
\begin{enumerate}
\item A rational polygon with $499$ sides is a universal cover of area
less than $0.84408099$.
\item A universal cover given by $4{,}854$ rational half-planes gives
$\Lambda<0.8440809854819883$.
\item Let $C$ be a convex universal cover. Suppose $t,d\in\R^2$ and
$b,h\in\R$ satisfy $t\cdot x\le b$ and $d\cdot x\le h$ for all $x\in C$.
Intersecting $C$ with all the half-planes
\begin{equation}\label{eq:contact-circle}
 (t+sd)\cdot x\le \|t+sd\|+b-\|t\|+sh,\qquad s\ge0,
\end{equation}
preserves universality.
\end{enumerate}
\end{theorem}

The formalized covers are separate witnesses. For the two newer
polygons Lean proves convexity and the area estimates. The geometric
placement argument for those polygons and the full lower-bound tree use
the additional checks specified in Section~\ref{sec:verify}.

\begin{theorem}[Regular-hexagon obstruction]\label{thm:hex-barrier}
Suppose a convex universal cover $K$ is contained in some regular hexagon
$\cH$ whose opposite sides are one unit apart. Then
\begin{equation}\label{eq:hex-barrier}
 \area(K)\ \ge\
 \frac{3\,508\,733\,100\,535\,515\,189\,222\,\sqrt3}
      {7\,200\,000\,000\,000\,000\,000\,000}
       \ >\ 0.844070000045304 .
\end{equation}
\end{theorem}

Let $\Lambda_{\rm hex}$ be the infimum in this restricted class and let
$U$ be the right endpoint in \eqref{eq:twosided}. Theorem~\ref{thm:hex-barrier}
gives the one-sided comparison
\[
  U-\Lambda_{\rm hex}<4.162\times10^{-6}.
\]
Neither rational witness of Theorem~\ref{thm:twosided} belongs to that
class, as shown in Section~\ref{sec:hexbarrier}. We do not assert an
ordering of $U$ and $\Lambda_{\rm hex}$. A cover of area below $0.844070$
must escape every unit-width regular hexagon. Section~\ref{sec:nonhex}
examines what can go wrong after that restriction is removed.

\input{figures/fig_covers}

\subsection{Relation to earlier bounds}

P\'al~\cite{Pal1920} used a hexagon of area $\sqrt3/2$ and obtained
$2-2/\sqrt3$ by removing two corners. Sprague~\cite{Sprague1936} and
Hansen~\cite{Hansen1992} refined the construction.
Baez, Bagdasaryan and Gibbs~\cite{BBG2015} revisited the small cuts and
obtained $0.8441153$. Gibbs~\cite{Gibbs2018} subsequently reported
$0.8440935944$. For the more recent computational literature we give
dated comparisons in Table~\ref{tab:history}, including preprints and
research software listed in the public problem register~\cite{Registry}.
The comparisons do not require accepting those reports as proved results.

Our upper construction uses Gu's angle selection and paired boundary
argument~\cite{Gu2026}, the support estimate of Tiruviluamala~\cite{Tiru2026}
and new support directions coupled to the same final isometry.
Our formalization adapts parts of Du's project~\cite{Du2026}, as detailed
in the \proofref{NOTICE}{source notices}. The two smaller formalized
examples allow one to inspect a complete proof independently of the
stronger numerical refinements.

\begin{table}[tb]
\centering
\caption{Selected comparisons. A decimal in the middle column is a reported
lower or upper threshold in the direction indicated. The last two rows
round \eqref{eq:twosided} outwards.}\label{tab:history}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}llp{6.25cm}@{}}
\toprule
Source & Threshold & Construction or input \\
\midrule
Brass and Sharifi~\cite{BrassSharifi2005} & $\ge 0.832$ & Disk, triangle and pentagon \\
Zeng~\cite{Zeng2026} & $\ge 0.834$ & Reuleaux hierarchy \\
Mishra~\cite{Mishra2026} & $\ge 0.8344$ & Three constant-width bodies \\
Tomar~\cite{Tomar2026} & $\ge 0.8366$ & Five test bodies \\
Blanco G\'omez~\cite{BlancoFive} & $>0.8372$ & Five-body computation \\
Correia~\cite{Correia2026} & $>0.8382$ & Two irregular pentagon tests \\
Blanco G\'omez~\cite{BlancoGomez2026} & $>0.8383$ & 55 blocks, used here \\
Blanco G\'omez~\cite{BlancoV2} & $>0.8385$ & Later 564-block certificate \\
\midrule
Gu~\cite{Gu2026}& $<0.844086188$ & Paired cuts \\
Du~\cite{Du2026}& $<0.84408135$ & Formalized polygonal cover \\
Tiruviluamala~\cite{TiruV3}& $<0.844081120$ & Refined chord estimate \\
Schoen~\cite{Schoen2026}& $<0.844080985438$ & Paired cuts with slanted sides \\
\midrule
This paper, \S\ref{sec:lower} & $>0.838850$ & Local seventh placements \\
This paper, \S\ref{sec:upper} & $<0.844074162$ & Common placement for all cuts \\
\bottomrule
\end{tabular}
\end{table}

For lower bounds, Brass and Sharifi~\cite{BrassSharifi2005} studied
the convex hull of a disk and two regular polygons. Replacing the polygons
by bodies of constant width strengthens the test without increasing the
number of placement parameters~\cite{Mishra2026}. Correia~\cite{Correia2026}
added irregular tests and links between pose boxes.
Blanco G\'omez~\cite{BlancoGomez2026,BlancoV2} allowed the two additional
tests to depend on the region of the common placement space.
We retain the smaller, 55-block partition and refine only its unresolved
leaves. This limits the extra dimensions to selected boxes and allows
the new information to be stored separately from the original tree.
Section~\ref{sec:storage} exploits this separation. A field-by-field
encoding reduces the full archive from $955.3$ to $778.4$ million bytes,
including a decoder. The verifier can read its original input unchanged.

%% file: figures/fig_covers.tex
\begin{figure}[tb]
\centering
\begin{tikzpicture}[font=\footnotesize\sffamily,line cap=round,line join=round]
 \begin{scope}[shift={(3.05,2.48)}]
  \filldraw[sea!10,draw=sea,line width=.82pt] (-2.02500,1.16913)--(-2.02500,-0.50869)--(-2.02498,-0.52042)--(-2.02492,-0.53333)--
(-2.02487,-0.54044)--(-2.02262,-0.58078)--(-2.02009,-0.58500)--(-2.01269,-0.59727)--
(-2.00579,-0.60862)--(-1.99847,-0.62059)--(-1.99094,-0.63278)--(-1.98843,-0.63684)--
(-1.46293,-1.48238)--(-1.45062,-1.50195)--(0.00000,-2.33827)--(1.51202,-1.46530)--
(1.51904,-1.45267)--(1.52583,-1.44034)--(1.53215,-1.42877)--(1.53896,-1.41620)--
(1.54573,-1.40360)--(2.02500,-0.50751)--(2.02500,1.16913)--(0.62309,1.97853)--
(0.61786,1.98154)--(0.60739,1.98754)--(0.59690,1.99351)--(0.56359,2.01237)--
(0.55432,2.01759)--(0.54423,2.02324)--(0.53503,2.02836)--(0.52557,2.03361)--
(0.51670,2.03850)--(0.50784,2.04335)--(0.49912,2.04811)--(0.49054,2.05277)--
(0.48123,2.05779)--(0.47193,2.06278)--(0.46317,2.06745)--(0.45451,2.07204)--
(0.44577,2.07666)--(0.43662,2.08145)--(0.41966,2.09030)--(0.41056,2.09502)--
(0.40145,2.09971)--(0.39076,2.10518)--(0.38003,2.11064)--(0.36929,2.11606)--
(0.35853,2.12145)--(0.34776,2.12680)--(0.33698,2.13212)--(0.32619,2.13740)--
(0.31539,2.14265)--(0.30458,2.14787)--(0.29375,2.15305)--(0.28292,2.15820)--
(0.27207,2.16331)--(0.26122,2.16839)--(0.25036,2.17343)--(0.23949,2.17844)--
(0.22861,2.18341)--(0.21772,2.18835)--(0.20682,2.19326)--(0.19591,2.19812)--
(0.18500,2.20296)--(0.17408,2.20776)--(0.16316,2.21252)--(0.15222,2.21725)--
(0.14128,2.22194)--(0.13034,2.22660)--(0.11939,2.23122)--(0.10843,2.23580)--
(0.09747,2.24035)--(0.08650,2.24487)--(0.07553,2.24934)--(0.06456,2.25379)--
(0.05358,2.25819)--(0.04259,2.26257)--(0.03161,2.26690)--(0.02062,2.27120)--
(0.00963,2.27547)--(-0.00046,2.27935)--(-0.00057,2.27939)--(-0.00069,2.27943)--
(-0.00080,2.27948)--(-0.00091,2.27952)--(-0.00103,2.27956)--(-0.00114,2.27961)--
(-0.00125,2.27965)--(-0.00137,2.27969)--(-0.00148,2.27974)--(-0.00159,2.27978)--
(-0.00171,2.27982)--(-0.00182,2.27987)--(-0.00193,2.27991)--(-0.00205,2.27995)--
(-0.00216,2.28000)--(-0.00227,2.28004)--(-0.00239,2.28009)--(-0.00250,2.28013)--
(-0.00261,2.28017)--(-0.00273,2.28022)--(-0.00450,2.27953)--(-0.02036,2.27337)--
(-0.03620,2.26714)--(-0.05201,2.26084)--(-0.06780,2.25448)--(-0.08356,2.24804)--
(-0.09930,2.24155)--(-0.23937,2.18319)--(-0.24995,2.17872)--(-0.25257,2.17754)--
(-0.26009,2.17412)--(-0.26759,2.17068)--(-0.27432,2.16758)--(-0.27897,2.16541)--
(-0.28387,2.16311)--(-0.28903,2.16067)--(-0.29446,2.15809)--(-0.30018,2.15534)--
(-0.30655,2.15225)--(-0.31282,2.14920)--(-0.31941,2.14596)--(-0.32633,2.14253)--
(-0.33358,2.13891)--(-0.34114,2.13511)--(-0.34900,2.13113)--(-0.35714,2.12697)--
(-0.36555,2.12265)--(-0.38920,2.11038)--(-0.40211,2.10366)--(-0.40435,2.10246)--
(-0.41506,2.09670)--(-0.42575,2.09091)--(-0.43642,2.08509)--(-0.46420,2.06979)--
(-0.48504,2.05807)--(-0.49981,2.04967)--(-0.51035,2.04362)--(-0.51210,2.04261) --cycle;
  \draw[quiet,densely dashed,line width=.56pt] (2.02500,1.16913)--(0.00000,2.33827)--(-2.02500,1.16913)--(-2.02500,-1.16913)--
(-0.00000,-2.33827)--(2.02500,-1.16913) --cycle;
  \draw[sea!40,line width=.45pt] (0,0) circle (2.025);
  \node[ink] at (0,.13) {$K_{218}$};
  \node[sea,font=\scriptsize\sffamily] at (0,-.21) {746 sides};
  \draw[accent,thick] (-1.44990,-1.50174) circle (.088);
  \draw[accent] (-1.44990,-1.50174) -- ++(-.38,-.42) node[below] {$p_*$};
  \draw[quiet] (2.025,1.05) -- (2.44,1.49) node[above] {$\mathcal H$};
 \end{scope}
 \begin{scope}[shift={(7.1,.34)}]
  \begin{scope}
   \clip (0,0) rectangle (6.63,4.08);
   \fill[sea!10] (0,0)-- (0.00000,1.02133)--(3.42666,2.82879)--(6.63000,2.82681) --(6.63,0)--cycle;
   \begin{scope}
    \clip (0,1.53) rectangle (6.63,4.08);
    \fill[accent!16] (0,0)-- (0.00000,1.02133)--(3.42666,2.82879)--(6.63000,2.82681) --(6.63,0)--cycle;
   \end{scope}
   \draw[sea,line width=1.05pt] (0.00000,1.02133)--(3.42666,2.82879)--(6.63000,2.82681);
   \draw[quiet,densely dashed] (0,1.53) -- (6.63,1.53);
  \end{scope}
  \draw[ink!30] (0,0) rectangle (6.63,4.08);
  \fill[accent] (4.08000,2.15332) circle (.045) node[above right,inner sep=1.6pt] {$p_*$};
  \draw[accent,thin,<->] (3.88,1.53)--(3.88,2.153);
  \node[accent,anchor=east,font=\scriptsize\sffamily] at (3.78,1.83) {outside $\mathcal H$};
  \node[quiet,anchor=east] at (6.44,1.23) {$-v\cdot x=1/2$};
  \node[sea,anchor=east] at (6.44,3.18) {tilted side};
  \draw[ink,thin,|-|] (.34,.39)--(1.36,.39);
  \node[ink,anchor=west,font=\scriptsize\sffamily] at (1.42,.39) {$2\times10^{-4}$};
 \end{scope}
 \node[ink] at (3.05,-.32) {\textbf{(a)} Initial hexagon and final cover};
 \node[ink] at (10.41,-.32) {\textbf{(b)} Local view in side coordinates};
\end{tikzpicture}
\caption{A cut that crosses the original hexagon. The overview samples the
polygonal boundary. The detail uses equal scales along the side and its
outward normal $-v$, where $v=(1/2,\sqrt3/2)$. The point
$p_*=(-0.358,-0.3708)$ satisfies every row of both rational tables, yet
$-v\cdot p_*>1/2$. The tinted strip in (b) is outside the hexagon.}
\label{fig:covers}
\end{figure}

%% file: sec_upper.tex
\section{Two rational universal covers}\label{sec:upper}

We prove the upper bound in Theorem~\ref{thm:twosided}. The construction
uses a hexagon to choose a first position. We then allow two of its
strips to determine the translation while we adjust the angle. This
allows simultaneous cuts on several parts of the boundary.
Throughout, a placement means a single isometric image of the whole
test body, with reflection allowed.

The order of the choices is essential. If $\mathcal A$ denotes all
the cutting inequalities $(m,H)$, the assertion to be proved is
\[
  \forall K\text{ of constant width one}\quad
  \exists g\in\Isom(\R^2)\quad
  \forall(m,H)\in\mathcal A,\qquad h_{gK}(m)\le H .
\]
Here $h$ denotes the support function. An isometry chosen after the
normal would not prove containment in the intersection. The argument
below gives the geometric reduction and the main comparisons. The
linked proofs and interval tables in~\cite{PhainonRepo2026} supply
the remaining finite checks.
In particular, we use the paired boundary of~\cite{Gu2026} and the
support-line estimate of~\cite{Tiru2026}. Our implementation adapts the formalization
in~\cite{Du2026}. All terminating decimals
in the construction denote rationals.

\subsection{Completion and choice of angle}

Write $h_K(m)=\max_{x\in K}m\cdot x$, $R_s$ for counterclockwise
rotation by $s$, $J=R_{\pi/2}$ and $\det(x,y)=Jx\cdot y$.
We may work with compact convex bodies of constant width one.
Indeed, extend a nonempty set of diameter at most one to a maximal
such set $K$ by Zorn's lemma, since unions of chains preserve the
diameter bound. Maximality gives
$K=\bigcap_{y\in K}\overline B(y,1)$, hence compactness and convexity.

For a unit vector $m$ let $x$ maximize $m\cdot x$ and put
$E=\{x-y:y\in K,\ |x-y|=1\}$. This set is nonempty, since otherwise compactness would allow a step along $m$.
Its vectors have pairwise scalar products at least $1/2$, so their
positive cone is closed. The cone contains $m$. Otherwise there is a
vector $z$ with $m\cdot z>0$ and $z\cdot e\le0$ for all $e\in E$. Subtracting
a small positive multiple of any member of $E$ makes the latter
inequalities uniformly strict. Then $x+tz$ for small $t>0$ lies in
every defining disk, by compactness for the nearly active disks and
uniform slack for the rest. This contradicts maximality of the
projection. Write $m=\sum_i\lambda_i e_i$ with $e_i\in E$,
$\lambda_i\ge0$. Since $\sum_i\lambda_i\ge1$, summing
$2(x-y)\cdot e_i\ge |x-y|^2$ with these weights gives
$|x-m-y|\le1$ for all $y\in K$. Thus $x-m\in K$. Any two opposite
contacts have projection difference one and distance at most one,
so they differ by $m$ and are unique.

Set
\[
 \omega=\pi/3,\quad r=\sqrt3/2,\quad u=(1,0),\quad v=(1/2,r),\quad
 w=v-u,\quad j=Jv,\quad k=-Jw .
\]
The function $g_K(s)=h_K(R_su)-h_K(R_sv)+h_K(R_sw)-1/2$
is translation invariant and $g_K(s+\omega)=-g_K(s)$.
At any zero, rotating by $-s$ and translating to make
$h(u)=h(v)=1/2$ centres all three strips. The image lies in
$\cH=\{y:|m\cdot y|\le1/2,\ m=u,v,w\}$ and contains the origin in
its interior, since $h(m)\ge1-1/\sqrt3$ for unit $m$.

For any prescribed $0<\delta<\omega/2$ one can centre so that
\begin{equation}\label{eq:balance-parity}
 g_K(-\delta)g_K(\delta)\le0 .
\end{equation}
For a piecewise linear antiperiodic function with nonzero knot values
the number of zeros modulo $\omega$ is odd. Two zeros at circular
distance $\delta$ suffice. Otherwise, count the zeros in the open
$\delta$-neighbourhood of each zero, including itself. The total is odd,
since each neighbouring pair contributes twice. Some neighbourhood
therefore has opposite signs at its ends. Uniform approximation and a
convergent subsequence of chosen zeros give the assertion for $g_K$.
Condition~\eqref{eq:balance-parity} survives every symmetry of $\cH$.
In a centred position the contacts on the negative sides are
\[
 M(d)=(-1/2,d),\qquad N(b)=-v/2+bj,\qquad L(c)=-w/2+ck
 \qquad (|b|,|c|,|d|\le r/3).
\]
Reflections $S,W$ in the axes $v,w$ send $(d,b,c)$ to $(c,-b,d)$
and $(b,d,-c)$ respectively.

\subsection{The first frame}

Fix
\[
 a=.125310885334202342200325408937543146313652273124842738957858 .
\]
Set $\psi=2\arctan(2a)$ and put $p=R_{-\psi}u$, $q=R_\omega p$. Write $\mathcal T(x,y)$ for the
left intersection of the unit circles about $x,y$ directed from $x$
to $y$. Define
\[
 \begin{aligned}
 \mathcal T(x,y)&=(x+y)/2+J(y-x)\sqrt{|y-x|^{-2}-1/4},\\
 X(b,c)&=\mathcal T(N(b),L(c)),\qquad
 D(c)=-r/2+c/2+\sqrt{1-(3/4+rc)^2}.
 \end{aligned}
\]
Indeed $|L(c)-M(d)|^2=3/4+r(c+d)+c^2+d^2-cd$ is symmetric and
increasing in both variables on $[a,r/3]^2$. Setting it equal to one
gives the decreasing involution $d=D(c)$ on $[a,D_a]$, $D_a=D(a)$.

The upper boundary uses a common tangent. Put
\[
 \begin{gathered}
 Q=L(a),\quad R=X(b_0,c_0),\quad d_0=D(c_0),\quad U=X(-b_0,d_0),\\
 l=R-Q,\qquad n=(l-\sqrt{|l|^2-1}\,Jl)/|l|^2,\quad t=Jn,\quad T=Q+n .
 \end{gathered}
\]
Choose $(b_0,c_0)$ by
\[
 |SU-(0,b_0+c_0)|^2=1/4,\qquad n\cdot(U-R)=0 .
\]
Take the unique root in the closed box of radius $10^{-29}$ in each
coordinate about
\[
 (.0368378715671511812792807558363583058,\
 .1256918459672859655071567605060094300).
\]
The \proofref{Upper218/Upper255/PROOF.zh.md}{frame proof (Sections 2--3)}
verifies that $x\mapsto x-MF(x)$, for the two residuals $F$ and a
rational approximate inverse Jacobian $M$, maps the box into itself
with maximum row sum of absolute derivatives below $10^{-6}$.
Here $M$ is invertible, $0<b_0<a<c_0<d_0<D_a<r/3$, and $T,R,U$
occur in that order. The first equation fixes the angle used in
\eqref{eq:balance-parity} by $R_\delta u=2(SU-(0,b_0+c_0))$ with
$0<\delta<\omega/2$.

For the curved continuation of $TRU$ put
\[
 \begin{gathered}
 \beta(y)=j\cdot y-\sqrt{1-(v\cdot y+1/2)^2},\quad
 \chi(y)=k\cdot y-\sqrt{1-(w\cdot y+1/2)^2},\\
 y_s=R+s(T-R),\quad
 \Gamma(s)=X(-\beta(y_s),D(\chi(y_s)))\quad (0\le s\le1).
 \end{gathered}
\]
Thus $\Gamma(0)=U$. Put $V=\Gamma(1)$, $I=X(a,a)$, $G=L(D_a)$,
$P_l=G+w$, $P_r=N(a)+v$. For the lower boundary define
\[
 \begin{gathered}
 Z=(1/2,-a),\quad H=Z-u,\quad Z_b=-N(a),\quad e_0=(-r,-1/2),\\
 R_0=(-r,1/2)/(2\cos(\pi/6-\psi)),\quad
 s_0=\sqrt{1-(1/2-(R_0)_1)^2}-(R_0)_2,\\
 m=1/2-E_*-e_0\cdot Z,\quad U_e=Z+me_0-\sqrt{1-m^2}\,Je_0,\quad
 T_e=\mathcal T((1/2,-s_0),Z_b),\\
 I_e=Z_b-q,\qquad I_c=M(a)+p .
 \end{gathered}
\]
The \proofref{Upper218/Upper255/local42/major57/sol74/spin127/advance133/FIRST255.zh.md}{two-reflection proof, Section 2}
isolates the root $E_*$ between $.00029467510$ and $.00029467511$.

The first frame $\Omega_*$ is bounded counterclockwise by the path
\[
 (-1/2,r/3),\, H,U_e,T_e,I_e,N(a),\,(0,-2r/3),\, G,I_c,Z,\,
 (1/2,r/3),\, P_r,I,T,R,U,V,P_l
\]
closed back to its first point. Use $\Gamma$ on $UV$ and short
counterclockwise unit arcs on $HU_e,T_eI_e,GI_c,P_rI,IT,VP_l$ with
respective centres $Z,Z_b,M(a),N(a),Q,G$. All other pieces are straight.
The frame proof checks convexity by the ordered normals of the pieces.
Figure~\ref{fig:upper-frame} shows where the straight segment and its
continuation enter the argument. In particular, the two points $R,U$
are constrained by the \emph{same} supporting line at $T$.

\input{figures/frame}

\subsection{The support inequalities}

Write $h$ for the support of the proposed final image. Put $e=.000255$,
$\epsilon=e/(a+r/3)$, $\beta_s=.005746$ and $\eta=a+.0006681$.
The root $d_*$ in the
\proofref{Upper218/Upper255/poly58/REACH255.zh.md}{tilted support proof, Section 1},
lies between $.0051057893911894487378681867$ and
$.0051057893911894487378681868$. We require
\begin{equation}\label{eq:main-upper}
 \begin{gathered}
 h(\pm u)=h(\pm w)=1/2,\qquad h(v),h(p),h(-q)\le1/2,\\
 h(-v-\epsilon j)\le1/2+\epsilon r/3,\qquad
 h(-q-\beta_s Jq)\le1/2+\beta_s(a-d_*).
 \end{gathered}
\end{equation}
Keep the lower chord $U_eT_e$ with outward normal $-J(T_e-U_e)$.
For the three lower arcs require $h(m)\le |m|+m\cdot C$ for the
following centre and normal pairs
\[
 (Z,\ m_2\le0),\qquad (Z_b,\ m\cdot Jq\ge0),\qquad
 (M(a),\ m\cdot Jp\le0).
\]
Indeed the two centred strips imply $|y|\le1$ on the body, so the
origin belongs to it by constant width. The $u$-contact is
$(1/2,d')$ with $d'\ge-a$ by the $p$ cut. Since $h(q),h(-p)\ge1/2$,
the body meets the corresponding lines of height $1/2$ at points
$Z_b+sJq$ with $s\le0$ and $M(a)+s'Jp$ with $s'\ge0$, by the $v$ and
$-u$ cuts. The unit disks about these three points give the claims.

The right arc is governed by the continuous piecewise affine function
$P$ through the 27 pairs $(X_i/10^6,Y_i/10^5)$ in the first two
columns of \proofref{Upper218/Upper255/terra213/cap216.py}{the array DATA}.
Its endpoints are $(0,0)$ and $(.16,1.50824)$. Require
\begin{equation}\label{eq:right-upper}
 h(v+xj)\le\sqrt{1+x^2}-1/2+ax-eP(x)\qquad(0\le x\le.16).
\end{equation}
The \emph{upper} inequalities consist of two families. The first,
along the long segment, uses $m(\lambda)=n+\lambda t$ and
$h(m(\lambda))\le |m(\lambda)|+m(\lambda)\cdot L(\eta)$ for
$-.022\le\lambda\le.008823$. Retain its last row and add one more.
For $m_0=m(.008823)$ and $m_1=m(.0134)$ they read
\begin{equation}\label{eq:longseg}
 \begin{aligned}
 h(m_0)&\le H_0=|m_0|+m_0\cdot L(\eta),\\
 h(m_1)&\le H_1=H_0+.004577(t\cdot U-.00659).
 \end{aligned}
\end{equation}
The second family, near $G$, has normals
$G_\ell=\sqrt{1-\ell^2}\,w+\ell k$. Its rows are
\begin{equation}\label{eq:wide218}
 h(G_\ell)\le1+G_\ell\cdot L(D_a-z)
             =1-\tfrac12\sqrt{1-\ell^2}+\ell(D_a-z).
\end{equation}
The exact list of $(\ell,z)$ is the union of the following sets.
At coincident arguments the larger $z$ gives the stronger bound.
\begin{itemize}
\item On $[0,.0195)$ use the step function in
\proofref{Upper218/Upper255/PROOF.zh.md}{the frame proof, Section 4.1},
zero below $.0068$ and right continuous. On $i\le2000\ell\le i+1$,
$39\le i\le159$, use linear interpolation between $L_i/10^8,H_i/10^8$
in the \proofref{Upper218/Upper255/local42/major57/sol74/spin127/advance133/arc218.json}{121 closed cells}.
Both endpoint conditions apply where cells meet.
\item At $\ell=i/2000$, $66\le i\le200$, use the 135 values in
\proofref{Upper218/Upper255/terra213/RIGHT216.zh.md}{the right-arc proof, Section 5}.
For $179\le i\le200$ also impose $z=Z_i/10^8$ from column two of
\proofref{Upper218/Upper255/terra213/audit218.json}{the array wide.rows}.
These extra bounds apply at the stated points only.
\end{itemize}

\subsection{Selecting a common placement}

\begin{lemma}[Initial placement certificate]\label{lem:upper-start}
There is a placement satisfying all the preceding inequalities, or
a centred placement in $\Omega_*$ satisfying at least one of
the following conditions.
\begin{enumerate}
\item Condition~\eqref{eq:balance-parity} holds.
\item Each hexagonal symmetry image stays more than $.00642$ from
$\{U-st:0\le s\le.04445\}$.
\item At least two of $|d|,|b|,|c|$ are less than $.115$.
\end{enumerate}
\end{lemma}

\begin{proof}
Start at the balance angle selected in \eqref{eq:balance-parity}.
Among the six normals $R_{i\omega}p$ at least three have support at
most $1/2$, one from each opposite pair. Two have indices of like
parity, so a hexagonal rotation gives $h(p),h(-q)\le1/2$.
These inequalities imply $d\ge-a$, $b\le a$. The three lower disks
give their arcs and, at $G$ with normal $G-M(a)$, give $c\le D_a$.
The disks at $N(b),L(c)$ now give $P_r I,VP_l$, respectively.
Consequently a ray from the origin to a point outside the frame
must cross its boundary on the path $\Pi=ITRUV$ or the chord $U_eT_e$.
Such a crossing is strictly within unit distance of every body point,
by taking a strict convex combination with the origin.

Suppose no hexagonal symmetry image fits. The sign classification in
\proofref{Upper218/Upper255/local42/major57/sol74/spin127/advance133/CHORD-INITIAL.zh.md}{the initial-chord proof, Section 2},
leaves paired upper crossings for $K,SK$ or paired lower crossings
for $K,WK$, after relabelling. Here is why the upper pair is excluded.
For crossings $x,y$ on $\Pi$, projecting from the contacts gives
\[
 \beta(x)<b<-\beta(y),\qquad \chi(x)<c,\qquad \chi(y)<d,\qquad
 \chi(y)<D(\chi(x)).
\]
The last inequality uses $|M(d)-L(c)|\le1$. Along $\Pi$, $\beta$ decreases strictly and $\chi$
is nondecreasing. At $R,U$ their pairs are $(b_0,c_0),(-b_0,d_0)$.
Thus a crossing on $ITR$ forces the other onto $UV$, and conversely.
If $y=\Gamma(s)$, then $\beta(x)<\beta(y_s)$ forces $x$ farther
along $TR$ towards $R$ than $y_s$. This contradicts
$\chi(y)=D(\chi(y_s))\ge D(\chi(x))$. Both crossings must lie on
the open segment $RU$.

To see the use of the two defining equations, let $n_i=R_\delta m_i'$
for $(m_0',m_1',m_2')=(u,v,w)$. Write
$-n_2=-\alpha w+\mu D_0$, $D_0=L(c_0)-M(d_0)$.
The frame proof, Section 3.2, checks $\alpha,\mu>0$ and $(D_0)_2<0$.
The $-w$ support and the disk at $M(d)$ give
\[
 g_K(\delta)\ge n_0\cdot Sy-n_1\cdot N(b)-1/2
              -\alpha/2-\mu(1+D_0\cdot M(d)).
\]
Replace $-b,d$ on the right by the tangent lower bounds for
$\beta(y),\chi(y)$ at $U$. Their coefficients are $\sin\delta$ and
$-\mu(D_0)_2$, both positive. The resulting affine function vanishes
at $U$ by $R_\delta u=2(SU-(0,b_0+c_0))$ and exceeds $.0000248$
at $R$. Interchanging the images gives $g_K(-\delta)>0$ as well,
contradicting~\eqref{eq:balance-parity}.

For the remaining pair the initial-chord proof, Sections 3--5,
bounds the two crossing parameters by $|x-Wy|\le1$. The order of
the tests matters here. Section 7 of the two-reflection proof tests
the signs of $g_K$ at $\pi/6\pm\gamma$, with $\gamma$ specified
there in Section 2. Signs $+,-$ in increasing order give a second balance angle.
The distance estimate at this angle excludes a paired upper crossing
and gives condition 2 whenever a symmetry fits. A repeated lower pair
is treated by the second sign test. The strict-sign argument gives
condition 3, while the reflection arguments in Sections 3--6 handle
the other signs, including equality, yielding a listed initial position
or their direct placement (F).

In (F) the $u,-v,-w$ contacts are $(1/2,d')$,
$-h(-v)v+b'j,L(c')$ with $d'>-.109$, $b'<.108$, $c'\le a$.
It gives \eqref{eq:main-upper} initially with $.0001$ replacing $e$
in $\epsilon$. Interpolate that row with $-2w=-v-2rj$ to obtain
the required tilt. The
\proofref{Upper218/Upper255/uw28/right74/right90/LAST255.zh.md}{lower chord criterion}
uses $d'>-.109$. The disk at the $-v$ contact gives
\eqref{eq:right-upper} since $P(x)\le57x$ and $.108<a-57e$.
The $L(c')$ disk gives the upper rows, including the added endpoint
since $m_1\cdot k>0$ and
$H_1-|m_1|-m_1\cdot L(\eta)>.000147$. Indeed the
\proofref{Upper218/Upper255/contact214/ENDPOINT214.zh.md}{endpoint comparison, Section 1},
gives margin greater than $.00015$ with $.006$ in place of $.00659$.
The \proofref{Upper218/Upper255/contact214/ENDPOINT215.zh.md}{strengthened comparison}
reduces that margin by exactly $.004577\cdot.00059=.00000270043$.
We use the strengthened value throughout.
\end{proof}

\begin{lemma}[Movement certificate]\label{lem:upper-move}
From any of the three initial positions of Lemma~\ref{lem:upper-start}
one obtains one placement satisfying \eqref{eq:main-upper} through
\eqref{eq:wide218}, the lower arcs and the lower chord.
\end{lemma}

\begin{proof}
We describe the case split in the
\proofref{Upper218/Upper255/terra213/JOINT218.zh.md}{joint certificate}.
The terms \emph{right} and \emph{left} refer to which cuts need
attention. At the outset test \emph{all} the upper rows, including
$m_1$ and the 22 strengthened rows. First use the right argument if
they all hold. In the other case use the left argument.

For a given centred body with contact triple $(d,b,c)$ and a prescribed
signed rotation $\theta$, there is a unique translation $T_\theta$
restoring the two strips $u,w$. Project the rotated contacts and use the
unit disks about their opposites to obtain
\[
 |u\cdot T_\theta-d\sin\theta|,\quad
 |w\cdot T_\theta+c\sin\theta|\ \le (1-\cos\theta)/2 .
\]
For example $u\cdot R_\theta(M(d)+u)=\frac12\cos\theta-d\sin\theta$
bounds the support from below, and $1+u\cdot R_\theta M(d)$ bounds
it from above. These bounds estimate a translation determined by the
actual body. They give no freedom to adjust the two coordinates for
different cuts.

\paragraph{Right argument.}
The \proofref{Upper218/Upper255/uw28/right74/right90/RIGHT255V.zh.md}{right proof (Sections 2--8)}
uses the stationary position first, then tests reflections. The
27-node right-arc proof replaces the older profile throughout.
For a centred image let $B=a-b$. If $B\ge57e$, the disk at $N(b)$
already gives \eqref{eq:right-upper}. If the second tilt fails,
the tilted support proof uses the actual $q$ contact. Among the
remaining cases with $B\ge57e$, use the short turn when
$b+c-d\ge.0008$. For $b+c-d<.0008$ both orientations fail the
second tilt and Sections 4--5 of the tilted support proof apply
the balance test. This leaves two orientations with triples $(d,b,c)$ and $(d,c,b)$ with
$0\le C=a-c\le B=a-b<57e$, after interchanging them if necessary.

Here is the angle selection in the main positive-turn case. Put
$\Delta=b+c-d>.061$ and $N_1=1/2+(d+c)/(2r)$. In the disk centred
at the moved $N(b)$, the first-order change in its support at $v+xj$
is $-\theta(\Delta+xN_1)$. By (10) of the right proof, for
$0\le\theta\le12e$ the remainder is at most $.751\theta^2$.
Thus $\theta(\Delta+xN_1)+Bx\ge eP(x)+.751\theta^2$
for every $x$ suffices. Take
\[
 \theta=\frac{e}{\Delta}\max_{0\le x\le.16}
 \frac{P(x)-Bx/e+E}{1+xN_1/\Delta} .
\]
The nonnegative error allowance $E$ covers the quadratic remainder
$.751\theta^2/e$. For $d>.056$ take $E=.751eW_*^2$ with the angular
speed limit $W_*$ of the applicable interval in Section 5 of the right
proof. For $d\le.056$ take
\[
 D_-=2a-2B-.056,\quad
 V_-=\min\{1,\max_x(P(x)-Bx/e)+.751e/D_-^2\},\quad
 E=.751e(V_-/D_-)^2 .
\]
Each linear fraction is maximized at a node of its interval. Section 4 of
the right-arc proof verifies the speed, tilt and $-w$ contact bounds
in (17) of the right proof by $6\cdot2\cdot27\cdot3\cdot4$ Bernstein
coefficients, all greater than $.000009549$. In particular the new
$-w$ contact is $L(c')$ with $c'\le\eta$. For $2e\le B\le57e$ the
comparison with the alternative negative turn reduces to 245
quadratic minima, each above $.00003315347815$ (right-arc proof,
Section 3). Thus at least one turn works. For the small range $B<2e$
the separate contact comparison of Section 7 of the right proof
keeps the same $q$ contact throughout. Section 8 covers a reflection
whose only outstanding upper failure is in the low part near $G$.
The strengthened endpoint and high rows in these exits are checked
in Section 1 of the endpoint comparison and Section 1 of the
\proofref{Upper218/Upper255/contact214/WIDE218.zh.md}{22-direction proof}.

\paragraph{Left argument.}
In the \proofref{Upper218/Upper255/local42/major57/sol74/spin127/advance133/LEFT255V.zh.md}{left proof, Section 2},
test both images related by $S$. In each image test the long rows
before the $G$ rows. We justify below the implication used in this
ordering, that failure only at a new high direction forces $c>.1344$
in that image. Then $d\le D(c)<.13355$, so its reflection cannot
also fail only in the high range. The low range and mixed cases
use Section 2 of the left proof with the
\proofref{Upper218/Upper255/contact214/EXTRA214.zh.md}{additional projections, Section 1}.
They either settle the placement, including the Section 8 case above,
or give the ordered pair $Y=(d,-B,c)$, $X=SY=(c,B,d)$ with
\[
 .0174<B\le a-57e,\qquad \eta<d<.13738,\qquad .13055<c\le D_a .
\]
Here $B$ is a contact coordinate, distinct from the right argument's
deficit. Both upper failures imply $c,d>\eta$, excluding condition 3
of Lemma~\ref{lem:upper-start}. In the sign-dependent cases a failure
point is within $.00642$ of the specified segment, excluding
condition 2. Condition 1 then orders the two signs. The full
conclusion used here is (161) of the left proof.

Fix the \emph{ordinary turn} of $Y$ by taking the largest $s$ in
\[
 0\le s\le\min\left\{30,\frac{r/3-B}{(a+r/3)(B+d-c)}\right\}
\]
for which $\theta=-es$ with $T_\theta$ satisfies the first tilt
in \eqref{eq:main-upper}. The test is closed by continuity.
Section 3 of the left proof gives $s>2.8$, all the lower, main and
right conditions, and the low $G$ range at this angle.

If a long row fails, use the critical placement of Section 5 or the
third placement of Section 4. In the critical placement rotate $X$ by
$-\tau$, centre $u,v$ and reflect in the vertical axis. Take a zero
of $g_X$ on $[\delta,\delta+2\arctan(.0022)]$ if present, otherwise
test the right endpoint. For the third placement begin with
$R_\omega Y$ and turn positively, restoring the two strips. On the
range $.0304\le B\le.11078$, $.00063\le z_0=D_a-c\le.0061$,
use the first solution of
\[
 1/2-h(v)=e\min\{.99720,(r/3+b')/(a+r/3)-.00075\},
\]
where $b'$ is the current $-v$ contact coordinate. Stop at
$\sin\theta=.01395$ for $z_0\le.00265$ or $.01780$ otherwise
if there is no solution. Section 4 tests the resulting image, with
the four endpoint comparisons of Section 2 of the right-arc proof
in the no-solution case. Every successful alternative gives the
\emph{entire} table.

For example, if only $m_1$ fails among the long rows, write a
violating point as $U-\xi t-\rho n$ and put $Y_0=m_0\cdot U-H_0$.
Then
\[
 Y_0-.008823\xi\le\rho<Y_0+.004577\cdot.00659-.0134\xi,\qquad \xi<.00659.
\]
The \proofref{Upper218/Upper255/terra213/ENDPOINT217.zh.md}{endpoint proof}
uses this restriction on the inverse image of the point. Its 128
closed rectangles are bisected 541 times. Of the 669 final rectangles,
357 pass to the third placement, 32 are excluded by height, 26 by
the tilt and 254 by a direct positive lower bound. These alternatives
settle the long-row failures before the moving high-direction estimates
use $H_1$.

\paragraph{The 22 directions.}
If a third placement succeeds, take it. Otherwise the ordinary turn
already satisfies the long rows. Section 6 of the left proof covers
all 121 cells at this fixed turn. Section 5 of the right-arc proof
covers the 135 additional directions. It remains to justify the
stationary test used above and the 22 final bounds at the same turn.

For $\ell=i/2000$, $179\le i\le200$, put $y=G_\ell$.
The 22-direction proof takes $Z_i$ to be the minimum of $950000$
and four certified lower bounds on the available inward shift times
$10^8$, rounded down. They cover the stationary test, large $z_0$,
small $B$ and the remaining ordinary turns. Two combinations of
previously established supports are especially useful. In each row
we know $h(q')\le1+q'\cdot L(C)$ and $h(v')\le H'$.
\[
\begin{array}{lccc}
 & q'& C &(v',H')\\ \hline
 \text{stationary or large shift}&G_{.082}&.1344&(m_0,H_0)\\
 \text{small }B\text{ after motion}&G_{.0895}&D_a-.0079815228&(m_1,H_1)
\end{array}
\]
In the stationary test $c\le.1344$ supplies the first bound by
the disk at $L(c)$. After motion put $x=es$.
At $\ell=.082$ the shift available in \eqref{eq:wide218} is at least
$z_0+.563x-(.370+.5/\ell)x^2$ by (50) of the left proof.
This increases for $.00085<x\le.00765$, the certified range.
It exceeds $D_a-.1344$ when $z_0\ge.008$, or when $s=30$
and $z_0\ge.0042$.
For $z_0<.00565$ and $B\le.0304$, Section 3 of the 22-direction
proof derives the second bound directly from the two contact deficits
at $.0895$, before any use of $Z_{179}$. The other cases are
the direct comparisons in Section 2 there. In particular the third
placement is invoked only within its stated $z_0$ range.

With $A=\det(v',y)/\det(v',q')$ and $B'=\det(y,q')/\det(v',q')$
we have $y=Aq'+B'v'$ and $A>0$, $B'\ge0$. Subadditivity therefore
reduces each required comparison to
\[
 \frac{1+y\cdot L(D_a)-A(1+q'\cdot L(C))-B'H'}{\ell}
 \ \ge\ \frac{Z_i}{10^8}.
\]
Section 2 of the joint certificate checks both rows by outward
rounding on a $10^{-66}$ grid. In the second row the least excess
is at $i=199$ and exceeds $.00000090082$. This argument uses real
supports before rounding any half-plane. Only the coefficients
depend on the normal. The body, rotation and translation are fixed
throughout the comparison.
\end{proof}

\subsection{From real supports to rational polygons}

By the two lemmas every test body admits a simultaneous placement.
To replace $h(m)\le H$ by $Ax_1+Bx_2\le C$ with integer data,
a sufficient test at scale $D=10^{26}$ is
\[
 C/D-H\ \ge\ |A/D-m_x|+|B/D-m_y|.
\]
Indeed the two centred strips give $|x_i|\le1$. The
\proofref{Upper218/Upper255/PROOF.zh.md}{row verification (Section 5)}
also uses direct tests at the integer normal. For example the lower
chord normal after rounding lies between $U_e-Z$ and $T_e-Z_b$,
in the union of the two cones cut by $-J(T_e-U_e)$. Each cone is
spanned by consecutive normals whose supports meet at one endpoint.
Consequently the maximum of $(A,B)\cdot U_e$ and $(A,B)\cdot T_e$
suffices for the intercept.

There is a further gain at the junction with the right arc. If
$h(a_1)\le b_1$, $h(a_2)\le b_2$ and $m=\alpha a_1+\beta a_2$ with
$\alpha,\beta\ge0$, then
\[
 h(m)\le |m|-\alpha(|a_1|-b_1)+\beta b_2 .
\]
Indeed $\alpha h(-a_1)\le h(-m)+\beta h(a_2)$, and opposite supports
sum to the norm. This is the contact-circle argument of
\eqref{eq:contact-circle}. It applies to the width-one body already
placed in the cover. The
\proofref{Upper218/Upper255/contact214/CONTACT214.zh.md}{junction certificate}
uses the certified integer rows for $x=.15897$ in
\eqref{eq:right-upper} and the first tilt in \eqref{eq:main-upper}
as $a_1,a_2$. For $m=10^6 a_1+kJa_1$, $k=5,10,\ldots,595$,
determinants verify the positive combination. Comparing square roots
by signed squaring gives 119 integer intercepts. These deductions
preserve the placement, as does discarding redundant inequalities.

Let $K_{218}$ and $K_{218}^{\mathrm{dense}}$ be the intersections
specified by the
\proofref{Upper218/Upper255/terra213/joined218.json}{compact}
and \proofref{Upper218/Upper255/terra213/dense218.json}{dense} integer
tables. The index $218$ identifies the data release. The tables
sample the same real support families. For example the
right arc contributes 345 and $16{,}409$ sides respectively. Among the
22 final directions, $i=179,\ldots,199$ contribute sides to each.

For consecutive rows $(A,B,C)$ and $(a,b,c)$ the intersection has
homogeneous coordinates $(Cb-Bc,Ac-Ca,Ab-Ba)$. Integer checks give
positive denominators, normals making one turn, and edges directed
along positive multiples of $J(A,B)$. Project the circuit on a fixed
edge normal starting at that edge. The projection first decreases
weakly and then increases weakly to its initial value. Thus every
vertex satisfies every half-plane. Conversely each direction belongs
to a cone of consecutive normals, so the corresponding intersection
point maximizes that projection over the intersection. This proves
boundedness and identifies the polygon with the convex hull of the
listed vertices.

For consecutive vertices $(x,y),(x',y')$, sum $(xy'-yx')/2$ rounded
down and $(x+x')(y'-y)/2$ rounded up, term by term on the $10^{-60}$
grid. The unrounded sums agree by telescoping. The
\proofref{Upper218/proof33.json}{area record} gives the enclosures in
Table~\ref{tab:upper-polys}, shortened outwards. The
\proofref{UpperReview/README.md}{independent area check} reconstructs
the convex hull of the intersections and sums triangle areas from
the interior point $(1/7,1/8)$.
\begin{table}[htbp]
 \centering
 \small
 \begin{tabular}{lrrr}
 \toprule
 Polygon & Sides & Strict lower endpoint & Strict upper endpoint\\
 \midrule
 $K_{218}$ & 746 & $.84407416471579134974876$ & $.84407416471579134974877$\\
 $K_{218}^{\mathrm{dense}}$ & $30{,}764$ & $.84407416185983639546983$ & $.84407416185983639546984$\\
 \bottomrule
 \end{tabular}
 \caption{Areas of the two rational universal covers.}
 \label{tab:upper-polys}
\end{table}
Hence $\Lambda<.84407416185983639547$. The area difference is between
$2.85595495427$ and $2.85595495428$ times $10^{-9}$. This measures
the gain between these two tables alone.

\paragraph{Where the final cover leaves the hexagon.}
The tilted row in \eqref{eq:main-upper} replaces one of the original
strip constraints. For a direct check of Figure~\ref{fig:covers}, both
tables have the same strictly positive minimum
\[
 \min_{(A,B,C)}(10^4 C+3580 A+3708 B)=132365246655536018863883272 .
\]
Thus $(-3580,-3708)/10^4$ lies strictly inside both polygons. It lies
outside $\cH$, since $3\cdot3708^2-6420^2=31392>0$. Even allowing the
hexagon to move does not give containment. With $q_0=10^{20}$, every
row has $C>0$ and
\[
 (q_0 C)^2\ge(q_0/2+1)^2(A^2+B^2).
\]
Both polygons therefore contain a disk of diameter $1+2\cdot10^{-20}$.
Supplement~P includes the short integer check \code{frame.py}.

%% file: figures/frame.tex
\begin{figure}[tb]
\centering
\begin{tikzpicture}[font=\footnotesize\sffamily,line join=round,line cap=round]
 \begin{scope}[shift={(3.13,2.76)}]
  \filldraw[fill=sea!8,draw=sea,line width=.8pt] (-2.275000,1.313472)--(-2.275000,-0.570165)--(-2.274999,-0.572477)--(-2.274998,-0.574789)--
(-2.274995,-0.577102)--(-2.274991,-0.579414)--(-2.274985,-0.581727)--(-2.274979,-0.584039)--
(-2.274971,-0.586352)--(-2.274962,-0.588664)--(-2.274952,-0.590977)--(-2.274941,-0.593289)--
(-2.274929,-0.595601)--(-2.274915,-0.597914)--(-2.274901,-0.600226)--(-2.274885,-0.602539)--
(-2.274868,-0.604851)--(-2.274850,-0.607163)--(-2.272325,-0.652478)--(-2.269911,-0.656504)--
(-2.267493,-0.660529)--(-2.265071,-0.664550)--(-2.262644,-0.668569)--(-2.260213,-0.672586)--
(-2.257778,-0.676600)--(-2.255339,-0.680612)--(-2.252896,-0.684621)--(-2.250449,-0.688628)--
(-2.247998,-0.692632)--(-2.245542,-0.696633)--(-2.243082,-0.700632)--(-2.240619,-0.704629)--
(-2.238151,-0.708623)--(-2.235679,-0.712614)--(-2.233202,-0.716603)--(-1.631277,-1.685126)--
(0.000000,-2.626944)--(1.698689,-1.646205)--(1.701132,-1.641819)--(1.703571,-1.637430)--
(1.706004,-1.633039)--(1.708433,-1.628645)--(1.710857,-1.624248)--(1.713276,-1.619849)--
(1.715690,-1.615447)--(1.718099,-1.611042)--(1.720503,-1.606634)--(1.722903,-1.602224)--
(1.725297,-1.597812)--(1.727687,-1.593396)--(1.730072,-1.588978)--(1.732452,-1.584558)--
(1.734827,-1.580134)--(1.737197,-1.575709)--(2.275000,-0.570165)--(2.275000,1.313472)--
(0.643723,2.255290)--(0.604970,2.277411)--(0.566002,2.299152)--(0.526823,2.320509)--
(0.487436,2.341481)--(0.447845,2.362065)--(0.408054,2.382260)--(0.368067,2.402064)--
(0.327888,2.421475)--(0.287521,2.440491)--(0.246969,2.459111)--(0.206236,2.477331)--
(0.165326,2.495152)--(0.124244,2.512570)--(0.082993,2.529584)--(0.041577,2.546193)--
(-0.000000,2.562396)--(-0.005110,2.560429)--(-0.010218,2.558457)--(-0.015324,2.556479)--
(-0.020427,2.554494)--(-0.025528,2.552503)--(-0.030627,2.550506)--(-0.035723,2.548503)--
(-0.040816,2.546494)--(-0.045907,2.544479)--(-0.050996,2.542457)--(-0.056083,2.540430)--
(-0.061166,2.538396)--(-0.066248,2.536356)--(-0.071327,2.534310)--(-0.076403,2.532258)--
(-0.081477,2.530200)--(-0.122989,2.513334)--(-0.297161,2.442565)--(-0.298499,2.441918)--
(-0.299846,2.441266)--(-0.301199,2.440610)--(-0.302560,2.439950)--(-0.303929,2.439285)--
(-0.305305,2.438616)--(-0.306689,2.437942)--(-0.308081,2.437263)--(-0.309480,2.436580)--
(-0.310888,2.435892)--(-0.312304,2.435200)--(-0.313727,2.434502)--(-0.315159,2.433800)--
(-0.316600,2.433093)--(-0.318048,2.432381)--(-0.319505,2.431664)--(-0.320971,2.430942)--
(-0.322445,2.430214)--(-0.323928,2.429482)--(-0.325420,2.428745)--(-0.326920,2.428002)--
(-0.328430,2.427254)--(-0.329949,2.426500)--(-0.331477,2.425741)--(-0.333014,2.424977)--
(-0.334560,2.424207)--(-0.336117,2.423431)--(-0.337682,2.422650)--(-0.339258,2.421863)--
(-0.340843,2.421070)--(-0.342438,2.420271)--(-0.344043,2.419466)--(-0.345658,2.418656)--
(-0.347284,2.417839)--(-0.348920,2.417016)--(-0.350566,2.416187)--(-0.352223,2.415351)--
(-0.353890,2.414509)--(-0.355569,2.413661)--(-0.357258,2.412806)--(-0.358959,2.411945)--
(-0.360670,2.411077)--(-0.362393,2.410202)--(-0.364128,2.409320)--(-0.377566,2.402457)--
(-0.390981,2.395549)--(-0.404373,2.388597)--(-0.417742,2.381601)--(-0.431087,2.374560)--
(-0.444409,2.367475)--(-0.457708,2.360346)--(-0.470983,2.353173)--(-0.484234,2.345956)--
(-0.497461,2.338695)--(-0.510664,2.331390)--(-0.523842,2.324041)--(-0.536996,2.316649)--
(-0.550126,2.309213)--(-0.563231,2.301733)--(-0.576311,2.294211) --cycle;
  \draw[quiet!60,dashed,thin] (2.275000,1.313472)--(0.000000,2.626944)--(-2.275000,1.313472)--(-2.275000,-1.313472)--
(-0.000000,-2.626944)--(2.275000,-1.313472) --cycle;
  \draw[quiet,densely dashed,thin] (-2.275000,0.570165)--(1.698689,-1.646205);
  \draw[accent,-{Stealth[length=4pt]},line width=.6pt] (1.631277,-1.685126)--(-0.081477,2.530200);
  \node[ink] at (-.72,.51) {$\Omega_*$};
  \node[accent] at (.94,.69) {$n$};
  \fill[ink] (-2.275000,0.570165) circle (.035) node[left] {$M(a)$};
  \fill[ink] (-1.631277,-1.685126) circle (.035) node[below left] {$N(a)$};
  \fill[ink] (2.275000,-0.570165) circle (.035) node[right] {$Z$};
  \fill[accent] (1.631277,-1.685126) circle (.037);
  \draw[accent,thin] (1.631277,-1.685126)--(1.59,-2.16) node[below right,inner sep=1pt] {$Q=L(a)$};
  \fill[ink] (1.698689,-1.646205) circle (.032);
  \draw[ink,thin] (1.698689,-1.646205)--(2.06,-1.75) node[right,inner sep=1pt] {$G$};
  \draw[accent,line width=1.6pt] (-2.273587,-0.629821) circle (.085);
  \draw[accent,thin] (-2.273587,-0.629821)--(-2.67,-1.05) node[left,inner sep=1pt] {$U_e T_e$};
  \draw[accent,line width=1.4pt] (-0.081477,2.530200)--(-0.122989,2.513334)--(-0.297161,2.442565);
  \draw[accent,thin] (-0.081477,2.530200)--(.51,2.81) node[right] {$TRU$};
 \end{scope}
 \begin{scope}[shift={(7.08,.55)}]
  \begin{scope}
   \clip (0,0) rectangle (7.04,4.57);
   \fill[sea!8] (1.076652,1.532688)--(1.042816,1.489962)--(1.008981,1.446969)--(0.975148,1.403709)--
(0.941316,1.360183)--(0.907486,1.316391)--(0.873657,1.272332)--(0.839830,1.228007)--
(0.806005,1.183415)--(0.772181,1.138557)--(0.738359,1.093432)--(0.704538,1.048041)--
(0.670720,1.002384)--(0.636902,0.956461)--(0.603087,0.910271)--(0.569273,0.863814)--
(0.535460,0.817092)--(0.501650,0.770103)--(0.467841,0.722848)--(0.434033,0.675326)--
(0.400228,0.627538)--(0.366424,0.579485)--(0.332622,0.531164)--(0.298821,0.482578)--
(0.265023,0.433725)--(0.231226,0.384606)--(0.197431,0.335221)--(0.163637,0.285570)--
(0.129846,0.235653)--(0.096056,0.185469)--(0.062268,0.135020)--(0.028481,0.084304)--
(-0.005303,0.033322)--(-0.039085,-0.017926)--(-0.072866,-0.069440)--(-0.106645,-0.121220)--(0,-1)--(7.10,-1)--(6.888116,-1.052922)--(6.851641,-0.540671)--(6.815140,-0.028844)--(6.778611,0.482557)--
(6.742055,0.993532)--(6.705473,1.504082)--(6.668863,2.014205)--(6.632227,2.523902)--
(6.606558,2.531163)--(6.580890,2.538270)--(6.555221,2.545226)--(6.529552,2.552028)--
(6.503883,2.558677)--(6.478214,2.565174)--(6.452544,2.571518)--(6.426875,2.577708)--
(6.401205,2.583746)--(6.375535,2.589632)--(6.349865,2.595364)--(6.324195,2.600943)--
(6.298525,2.606370)--(6.272854,2.611644)--(6.247183,2.616765)--(6.221513,2.621733)--
(6.195842,2.626548)--(6.170171,2.631210)--(6.144499,2.635720)--(6.118828,2.640076)--
(6.093157,2.644280)--(6.067485,2.648331)--(6.041814,2.652229)--(6.016142,2.655974)--
(5.990470,2.659567)--(5.964798,2.663006)--(5.939126,2.666293)--(5.913454,2.669427)--
(5.887782,2.672407)--(5.862109,2.675236)--(5.836437,2.677911)--(5.810765,2.680433)--
(5.785092,2.682802)--(5.759420,2.685019)--(5.733747,2.687083)--(5.708074,2.688994)--
(5.682402,2.690752)--(5.656729,2.692357)--(5.631056,2.693809)--(5.605383,2.695108)--
(5.579711,2.696255)--(5.554038,2.697248)--(5.528365,2.698089)--(5.502692,2.698777)--
(5.477019,2.699312)--(5.451346,2.699694)--(5.425673,2.699924)--(5.400000,2.700000)--(4.769747,2.700000)--(2.125349,2.700000)--(2.125349,2.700000)--(2.109524,2.684872)--(2.093632,2.669594)--(2.077671,2.654164)--
(2.061641,2.638582)--(2.045541,2.622846)--(2.029371,2.606955)--(2.013131,2.590909)--
(1.996819,2.574705)--(1.980435,2.558343)--(1.963979,2.541821)--(1.947450,2.525139)--
(1.930848,2.508295)--(1.914171,2.491288)--(1.897420,2.474117)--(1.880594,2.456780)--
(1.863692,2.439276)--(1.846714,2.421603)--(1.829659,2.403761)--(1.812526,2.385749)--
(1.795315,2.367563)--(1.778026,2.349205)--(1.760657,2.330671)--(1.743208,2.311960)--
(1.725678,2.293071)--(1.708067,2.274003)--(1.690375,2.254753)--(1.672599,2.235321)--
(1.654740,2.215705)--(1.636798,2.195903)--(1.618771,2.175913)--(1.600658,2.155735)--
(1.582460,2.135365)--(1.564175,2.114804)--(1.545802,2.094048)--(1.527342,2.073096)--
(1.508792,2.051947)--(1.490153,2.030598)--(1.471424,2.009048)--(1.452604,1.987295)--
(1.433692,1.965336)--(1.414687,1.943171)--(1.395589,1.920797)--(1.376397,1.898212)--
(1.357109,1.875414)--(1.337727,1.852402)--(1.318247,1.829172)--(1.298670,1.805723)--
(1.278995,1.782053)--(1.259221,1.758160)--(1.239347,1.734041)--(1.219372,1.709694)--
(1.199296,1.685117)--(1.179117,1.660307)--(1.158835,1.635263)--(1.138448,1.609981)--
(1.117956,1.584460)--(1.097358,1.558696)--(1.076652,1.532688)--cycle;
   \draw[quiet,dashed,thin] (0,2.70)--(7.04,2.70);
   \draw[sea,line width=1pt] (6.888116,-1.052922)--(6.851641,-0.540671)--(6.815140,-0.028844)--(6.778611,0.482557)--
(6.742055,0.993532)--(6.705473,1.504082)--(6.668863,2.014205)--(6.632227,2.523902)--
(6.606558,2.531163)--(6.580890,2.538270)--(6.555221,2.545226)--(6.529552,2.552028)--
(6.503883,2.558677)--(6.478214,2.565174)--(6.452544,2.571518)--(6.426875,2.577708)--
(6.401205,2.583746)--(6.375535,2.589632)--(6.349865,2.595364)--(6.324195,2.600943)--
(6.298525,2.606370)--(6.272854,2.611644)--(6.247183,2.616765)--(6.221513,2.621733)--
(6.195842,2.626548)--(6.170171,2.631210)--(6.144499,2.635720)--(6.118828,2.640076)--
(6.093157,2.644280)--(6.067485,2.648331)--(6.041814,2.652229)--(6.016142,2.655974)--
(5.990470,2.659567)--(5.964798,2.663006)--(5.939126,2.666293)--(5.913454,2.669427)--
(5.887782,2.672407)--(5.862109,2.675236)--(5.836437,2.677911)--(5.810765,2.680433)--
(5.785092,2.682802)--(5.759420,2.685019)--(5.733747,2.687083)--(5.708074,2.688994)--
(5.682402,2.690752)--(5.656729,2.692357)--(5.631056,2.693809)--(5.605383,2.695108)--
(5.579711,2.696255)--(5.554038,2.697248)--(5.528365,2.698089)--(5.502692,2.698777)--
(5.477019,2.699312)--(5.451346,2.699694)--(5.425673,2.699924)--(5.400000,2.700000);
   \draw[accent,line width=1.1pt] (5.400000,2.700000)--(2.125349,2.700000);
   \draw[sea,line width=1pt] (2.125349,2.700000)--(2.109524,2.684872)--(2.093632,2.669594)--(2.077671,2.654164)--
(2.061641,2.638582)--(2.045541,2.622846)--(2.029371,2.606955)--(2.013131,2.590909)--
(1.996819,2.574705)--(1.980435,2.558343)--(1.963979,2.541821)--(1.947450,2.525139)--
(1.930848,2.508295)--(1.914171,2.491288)--(1.897420,2.474117)--(1.880594,2.456780)--
(1.863692,2.439276)--(1.846714,2.421603)--(1.829659,2.403761)--(1.812526,2.385749)--
(1.795315,2.367563)--(1.778026,2.349205)--(1.760657,2.330671)--(1.743208,2.311960)--
(1.725678,2.293071)--(1.708067,2.274003)--(1.690375,2.254753)--(1.672599,2.235321)--
(1.654740,2.215705)--(1.636798,2.195903)--(1.618771,2.175913)--(1.600658,2.155735)--
(1.582460,2.135365)--(1.564175,2.114804)--(1.545802,2.094048)--(1.527342,2.073096)--
(1.508792,2.051947)--(1.490153,2.030598)--(1.471424,2.009048)--(1.452604,1.987295)--
(1.433692,1.965336)--(1.414687,1.943171)--(1.395589,1.920797)--(1.376397,1.898212)--
(1.357109,1.875414)--(1.337727,1.852402)--(1.318247,1.829172)--(1.298670,1.805723)--
(1.278995,1.782053)--(1.259221,1.758160)--(1.239347,1.734041)--(1.219372,1.709694)--
(1.199296,1.685117)--(1.179117,1.660307)--(1.158835,1.635263)--(1.138448,1.609981)--
(1.117956,1.584460)--(1.097358,1.558696)--(1.076652,1.532688)--(1.076652,1.532688)--(1.042816,1.489962)--(1.008981,1.446969)--(0.975148,1.403709)--
(0.941316,1.360183)--(0.907486,1.316391)--(0.873657,1.272332)--(0.839830,1.228007)--
(0.806005,1.183415)--(0.772181,1.138557)--(0.738359,1.093432)--(0.704538,1.048041)--
(0.670720,1.002384)--(0.636902,0.956461)--(0.603087,0.910271)--(0.569273,0.863814)--
(0.535460,0.817092)--(0.501650,0.770103)--(0.467841,0.722848)--(0.434033,0.675326)--
(0.400228,0.627538)--(0.366424,0.579485)--(0.332622,0.531164)--(0.298821,0.482578)--
(0.265023,0.433725)--(0.231226,0.384606)--(0.197431,0.335221)--(0.163637,0.285570)--
(0.129846,0.235653)--(0.096056,0.185469)--(0.062268,0.135020)--(0.028481,0.084304)--
(-0.005303,0.033322)--(-0.039085,-0.017926)--(-0.072866,-0.069440)--(-0.106645,-0.121220);
  \end{scope}
  \draw[quiet!34] (0,0) rectangle (7.04,4.57);
  \fill[ink] (6.632227,2.523902) circle (.04) node[above,inner sep=3pt,yshift=2pt] {$I$};
  \fill[accent] (5.400000,2.700000) circle (.04) node[above] {$T$};
  \fill[accent] (4.769747,2.700000) circle (.04) node[above] {$R$};
  \fill[accent] (2.125349,2.700000) circle (.04) node[above] {$U$};
  \fill[ink] (1.076652,1.532688) circle (.04) node[below right] {$V$};
  \node[sea] at (.61,2.10) {$\Gamma$};
  \draw[sea,thin,->] (.84,2.08)--(1.38,2.03);
  \draw[ink,thin,-{Stealth[length=4pt]}] (3.92,3.55)--(2.88,3.55) node[left] {$t$};
  \draw[ink,thin,-{Stealth[length=4pt]}] (3.92,3.55)--(3.92,4.21) node[right] {$n$};
  \draw[quiet,thin,|-|] (2.78,.55)--(3.42,.55);
  \node[quiet,anchor=west,font=\scriptsize\sffamily] at (3.48,.55) {$0.01$};
  \draw[quiet,thin,|-|] (6.51,.55)--(6.51,1.5);
  \node[quiet,anchor=east,font=\scriptsize\sffamily] at (6.42,1.03) {$0.001$};
 \end{scope}
 \node[ink] at (3.13,-.31) {\textbf{(a)} The first frame};
 \node[ink] at (10.60,-.31) {\textbf{(b)} The upper boundary near $T$};
\end{tikzpicture}
\caption{The first placement. In (a), $G=L(D_a)$ satisfies $|G-M(a)|=1$,
and $T=Q+n$ is the point of tangency of the unit circle about $Q$.
In (b), read from right to left in the direction $t=Jn$. The circular
arc $IT$ meets the straight segment $TRU$, followed by $\Gamma$ from
$U$ to $V$. The height in the normal direction is enlarged by a factor
of about $15$ relative to the tangential scale.}
\label{fig:upper-frame}
\end{figure}

%% file: sec_lower.tex
\section{A lower bound from simultaneous placements}\label{sec:lower}

We prove the lower inequality in Theorem~\ref{thm:twosided}. For every convex universal cover $K$ we obtain
\begin{equation}\label{eq:lower-numerator}
  2^{56}\area(K)\ \ge\ N,\qquad N=60\,445\,512\,758\,990\,871.
\end{equation}

We follow the finite test method of Correia~\cite{Correia2026} and reuse the H8C-1 certificate of Blanco G\'omez~\cite{BlancoGomez2026} for $0.8383$. A subsequent version gives $0.8385$~\cite{BlancoV2}. We recheck the original subdivision and area witnesses. Where these fall short, our supplemental certificate lets a seventh placement contribute to several disjoint angular sectors at once~\cite{PhainonRepo2026}.

\subsection{The test family and the common coordinates}

Translate $K$ so that it contains the disk $D=\overline B(0,1/2)$. Every nonzero $p\in K$ forms a triangle of area $\|p\|/2$ with a perpendicular diameter of $D$. Thus we can assume $K$ bounded. Taking its closure preserves area since $(1-\epsilon)\overline K\subset K$ for $0<\epsilon<1$. Indeed, for $x\in\overline K$ and $y\in K$ sufficiently close, $(1-\epsilon)(x-y)\in\epsilon D$.

Write $u_\phi=(\cos\phi,\sin\phi)$. For $n=3,5,7,9,11$ let
\[
 v_j=\frac{u_{2\pi j/n}}{2\cos(\pi/(2n))},\qquad
 R_n=\bigcap_{j=0}^{n-1}\overline B(v_j,1).
\]
We use the following elementary observation twice. If a disk of radius $R$ contains the endpoints $o+Re_i$ of a minor arc of radius $R$, it contains that arc. For its centre $p$ the endpoint inequalities are
$(p-o)\cdot e_i\ge\|p-o\|^2/(2R)$. Normalizing a convex combination of the two unit radii preserves this lower bound.

For $n=2k+1$ the two vertices farthest from $v_j$ are $v_{j+k}$ and $v_{j+k+1}$, both at distance one. All vertices lie in $R_n$, so the unit arc about $v_j$ between those two vertices lies in $R_n$. For each of its outward normals $m$, the points $v_j+m$ and $v_j$ support $R_n$ in directions $m$ and $-m$. Indeed $-m$ lies between the two disk normals at $v_j$. These normal intervals have length $\pi/n$ and centres $2\pi j/n+\pi$. Together with their opposites they cover a turn. Thus $R_n$ has width one.

The remaining $18$ tests are defined by finite rational sets $P$ of diameter at most one, symmetric about the vertical axis. We take the intersection $C(P)$ of all unit disks containing $P$, which inherits this symmetry. For $x\in C(P)$ we have $\|x-p\|\le1$ for every $p\in P$, since the disk about $p$ contains $P$. Hence $\overline B(x,1)$ also contains $P$, and therefore contains $C(P)$. This proves $\diam C(P)\le1$. All $24$ tests have a reflection symmetry. Composing an orientation-reversing placement with a reflection symmetry of its source gives the same image by a direct motion.

Choose a copy of $R_3$ and rotate the whole configuration about the origin to make it $R_3+t_3$. Rotations of the configuration through $120^\circ$ and the intrinsic $72^\circ$ period of $R_5$ reduce their relative angle modulo $24^\circ$. Reflection in the horizontal axis then reduces it to $[0,12^\circ]$. The eight shared coordinates are
\[
 (t_3,\theta_5,t_5,\theta_7,t_7),\qquad
 0\le\theta_5\le\pi/15,\qquad 0\le\theta_7\le 2\pi/7 .
\]
Each block adds two of the other twenty tests, giving fourteen coordinates. Each adds two translation components and one angle in $[0,2\pi/n]$ for $R_n$ or $[0,2\pi]$ for $C(P)$. Universality puts all six copies in the same $K$, with independent motions and possible overlaps.

\subsection{Inner samples and translation bounds}

Put $Q=2^{55}$. The certificate uses $11{,}200$ points on the grid $Q^{-1}\Z^2$, comprising $1{,}536$ for $D$, $64n$ for each $R_n$ and $7{,}424$ for the sets $P$. The points need not lie on the boundary. The \proofref{Lower850/lower/bodies.py}{sample checks} test squared norms for $D$, distances at most $1-4/Q$ from approximations to every defining centre for $R_n$, and all pairwise distances and the reflection permutation for each $P$. The centre errors are below $4/Q$ by the trigonometric bounds given below and $\cos(\pi/(2n))>4/5$.

Write $[x,z]=\det(x,z)$. Each cyclic sample list satisfies
\[
 \|x\|<0.58,\qquad 10^{-4}<\ell=\|z-x\|<1/40,\qquad [x,z]>r\ell
\]
for successive points $x,z$. The verifier counts exactly one crossing of the positive horizontal ray, assigning a vertex on the ray to its incoming edge. The triangles $0xz$ therefore fill one turn and reach distance at least $r$ on every ray. This verifies centred inner disks with radii
\[
 (r_D,r_3,r_5,r_7,r_9,r_{11})=(0.499,0.422,0.474,0.487,0.492,0.494),
 \qquad r_{C(P)}=0.460 .
\]
For $R_5,R_7,\{R_9,R_{11}\},C(P)$ take displacement thresholds $l=0.15,0.10,0.09,0.20$, respectively. At displacement at least $l$, convexity gives the hull of two radius-$r$ disks, one inside $D$. Its area is at least $\pi r^2+2rl>0.842466$.

For $R_3$ the required threshold is $\rho=1441/20000$. We give the argument behind the \proofref{Lower850/frame/cutoff29.py}{rational cutoff test}. The area $A(t)$ of $\conv(D\cup(R_3+t))$ is convex along any line of translations. Take this line as horizontal. At fixed height, the possible triples $(\lambda,p,q)$ giving $(1-\lambda)p+\lambda(q+t)$ with $p\in D$, $q\in R_3$, $0\le\lambda\le1$ are independent of the horizontal displacement. The section length is the supremum minus the infimum of affine functions. Integration proves convexity. Threefold symmetry implies $A(0)\le A(t)$ by averaging the three rotated vectors. Thus $A$ is nondecreasing on each ray, and symmetry reduces the check to $t=\rho u_\theta$, $0\le\theta\le\pi/3$.

The same convexity holds for the hull of two inner sample polygons. At each anchor translation the verifier checks a polygon of sample vertices with strict left turns and winding number one, containing all samples. Keeping these labels gives an affine shoelace area in $t$ since all moving vertices translate together. The polygon stays convex locally. Its affine area is therefore a local lower bound with equality at the anchor, hence a global lower bound by convexity. Substituting $q=\tan(\theta/2)$ and multiplying by $1+q^2$ makes comparison with $0.8390831$ quadratic. The \proofref{Lower850/frame/cutoff66.json}{cutoff record} uses $2{,}819$ initial samples at $13$ anchor directions, with finer samples at five of these. On each of the twelve closed intervals covering $[0,0.577351]$, at least one such quadratic is positive at both endpoints and at any interior minimum. Since $0.577351>1/\sqrt3$, this proves $A(t)>0.8390831$ whenever $\|t\|\ge\rho$.

\subsection{Fans with curved edges}

A \emph{slot} indexes one placed test. A \emph{column} consists of a cyclic sequence of runs in the first six slots. Each run follows a sample list forward from one index to another, taking no steps for equal indices. A straight \emph{bridge} joins the last point of each run to the first of the next, always in a different slot. We count twice the area, so a positively oriented triangle $0xz$ contributes $[x,z]$.

\begin{lemma}\label{lem:lower-fan}
Suppose that all bridge determinants are strictly positive throughout a pose box and the column winds once at a reference pose in the box. Then throughout the box, for placements in $K$, the sum of the edge determinants plus $\ell^3/(6R)$ for each within-run chord is at most $2\area(K)$. Here $R=1/2$ for $D$ and $R=1$ otherwise.
\end{lemma}

\begin{proof}
Both components of each translation have magnitude below $0.201$ by the cutoffs and box limits. Thus every within-run chord has signed line distance from zero greater than $0.422-0.201\sqrt2>0.137$, with zero on the left. This holds as the translation grows linearly from zero, so each full sample list still winds once. Every proper forward run turns by less than $2\pi$. Its crossing count is therefore obtained by comparing its endpoint angles in $[0,2\pi)$, even if the run contains many chords. We add these counts to the bridge crossings and require the sum to be one. Strict positivity of all consecutive determinants makes each angular step continuous in $(0,\pi)$. Their sum divided by $2\pi$ is integer-valued and hence constant on the box. This separate winding check rules out multiple turns.

For a within-run chord take the minor arc on its right of radius $R$. The disk observation above puts the arc in the test, and convexity includes its segment. Let $\nu$ be the outward normal along this arc and $p$ the corresponding point. The sine of the angle from the right chord normal to $\nu$ has magnitude at most $\ell/(2R)<0.025$. Each endpoint has norm below $0.865$ and is within $0.025$ of $p$. Hence
\[
 p\cdot\nu>0.137\sqrt{1-0.025^2}-0.865\cdot0.025-0.025>0 .
\]
The polar angle increases along the arc, since its positive unit tangent is the quarter-turn of $\nu$. The arc is in a ball of radius $0.025$ about its first endpoint, disjoint from zero. Its angular span is therefore less than $\pi$. The entire segment stays in the chord's sector, opposite the triangle across the chord. Its thickness at abscissa $u$ along the chord from its midpoint is
\[
 \sqrt{R^2-u^2}-\sqrt{R^2-\ell^2/4}
 \ \ge\ \frac{\ell^2/4-u^2}{2R}.
\]
Twice the integral over $[-\ell/2,\ell/2]$ gives the stated bonus. The sectors have disjoint interiors by the winding check. All triangles belong to $K$ by convexity.
\end{proof}

\subsection{A seventh placement and simultaneous bridge replacements}

Either of two operations can extend a fourteen-dimensional box to one seventeen-dimensional child. Neither can be nested. Operation \code{T} appends the full three-dimensional pose box of a test chosen from the twenty additional tests. Universality supplies a placement there unless a translation cutoff proves the bound.

Operation \code{U} copies one of the two additional slots, $s=4$ or $5$ in zero-based indexing. If $X$ is the current box and $\pi_s$ extracts its three coordinates for slot $s$, the new domain is $X\times\pi_s X$. For every realized pose $x\in X$, the same image in $K$ realizes $(x,\pi_s x)$. Checking the whole product covers this \proofref{Lower850/area/REUSE.zh.md}{diagonal}, even after bisections separate the two sets of coordinates. No second distinct copy is needed. This relaxation allows independent variables for the two slots in the calculation below.

\begin{proposition}[Multiple bridges]\label{prop:lower-bridges}
Select distinct bridges of a column as in Lemma~\ref{lem:lower-fan}
and Figure~\ref{fig:bridges}. For each $x\to z$ take a sample $y$
from the same seventh placement. Let $s,f,g$ bound $Q[x,z],Q[x,y],Q[y,z]$ from below throughout the box, with $s>0$. Put $D_0=1024$ and set
\[
 a_z=\max\{0,1+\lfloor-D_0 f/s\rfloor\},\quad
 a_x=\max\{0,1+\lfloor-D_0 g/s\rfloor\},\quad
 H=D_0+a_x+a_z .
\]
The column bound on twice the area remains valid with all bridges corrected simultaneously, each by the additive term
\begin{equation}\label{eq:lower-bridge}
  \frac{D_0}{H}\bigl([x,y]+[y,z]-[x,z]\bigr).
\end{equation}
\end{proposition}

\begin{proof}
The point $y'=(a_xx+D_0y+a_zz)/H$ belongs to $K$. We have
$QH[x,y']\ge D_0 f+a_zs>0$ and $QH[y',z]\ge D_0 g+a_xs>0$.
Since $[x,z]>0$, these inequalities say precisely that $y'$ lies in the open positive cone of $x,z$. Replace the triangle $0xz$ by $0xy'$ and $0y'z$. Expanding their determinants gives the signed change~\eqref{eq:lower-bridge}. It can be negative. Each replacement uses only its own original sector and leaves the circular segments unchanged. This remains true for bridges sharing an endpoint, for the last bridge across the angular cut, and when the same sample $y$ is used several times.
\end{proof}

\input{figures/bridges}

A \code{B} leaf in a seventeen-dimensional subtree records such columns, listing the selected bridges in strictly increasing order. The verifier rejects $H>4096D_0$, which excludes any coefficient clipped at $4096D_0$. Different columns may overlap. We average their bounds with positive weights at the \emph{same} pose before minimizing. This can improve on averaging separate minima when different columns are weakest at different corners. For fixed columns the \proofref{Lower850/area/SEARCH.zh.md}{search} seeks nonnegative weights summing to one that maximize a common lower bound over the sign vectors. Only the proposed columns and their positive integer weights enter verification.

\subsection{Uniform bounds on a pose box}

Let $O_\theta$ be rotation by $\theta$ and $J=O_{\pi/2}$. For a slot with central angle $\theta_0$ and half-width $h\le\pi$ write $r=O_{\theta_0}v$ for a local sample $v$. The verifier encloses its possible positions by
\[
 \tau+(1-d+dX)r+eYJr,\qquad
 \tau=t+(h_1u_1,h_2u_2),\qquad |u_1|,|u_2|,|X|,|Y|\le1.
\]
For each translation component we round its midpoint down and add two grid units to the rounded-down half-width. The numbers $d,e\le1$ bound $(1-\cos h)/2$ and $\sin(\min\{h,\pi/2\})$ from above. Thus the cosine and sine of each allowed increment have the displayed form. The four variables are shared across all samples and columns of that slot. Allowing the variables to range independently over the cube enlarges the parameter domain.

A bridge joins distinct slots, so its determinant has degree at most two and is affine in each variable separately. The same property holds for~\eqref{eq:lower-bridge}, since $H$ is fixed for the entire box. For a run with local points $v_0,\ldots,v_k$ we first use the exact identity
\[
 \sum_{i<k}[\tau+O_\theta v_i,\tau+O_\theta v_{i+1}]
 =\sum_{i<k}[v_i,v_{i+1}]+[\tau,O_\theta(v_k-v_0)] .
\]
Only then do we substitute the enclosure. This order preserves rotation invariance and avoids squares of the angle variables.

\paragraph{Outward rounding.}
The \proofref{Lower850/lower/engine.c}{first verifier} uses units of $1/Q$ for coordinates and doubled areas. Its preliminary trigonometric scale is $U=2^{144}$. Machin's formula with $45$ alternating terms for each arctangent bounds the error in $\pi$ by $1024/U$ including integer rounding. After reduction the angle error is below $4097/U$. For $|a|\le4$ the Taylor recurrence for $a^j/j!$ has error in units of $1/U$ bounded by $E_j\le1+4E_{j-1}/j$, $E_0=0$. Thus the accumulated error through degree $91$ is at most $91\exp(4)$. The tail costs less than one unit since $4^{92}U<92!$. A bound of $20000/U$ for each function suffices. The half-width bounds use two extra $Q$-grid units before capping at one.

The verifier rounds the local determinants and the chord bonuses down separately. Each component of the central rotated point has error below two units, using $\|v\|<0.58$ and rounding the sine, cosine and final component. In the affine expression the two rotation coefficients have magnitude at most one. Their propagated error and three product roundings cost less than seven units per component. On the enlarged cube the norm is below $(0.58+0.201)\sqrt2<1.105$. By bilinearity the determinant error from these coordinates is bounded in units by
\[
  2(1.105)\,7\sqrt2+98/Q<23 .
\]
Including at most $25$ rounded determinant terms per bridge, the error is below $50$ units. For a run correction the endpoint difference has component error below $14$ units, and $\|\tau\|_\infty<0.201$. The error including nine determinant roundings is below $4(0.201)7+9<20$ units. The verifier deducts $256m$ units for a column of $m$ runs and $m$ bridges.

To obtain $s,f,g$, subtract the absolute sum of the nonconstant coefficients and $256$ units from the rounded constant of each determinant. For every original bridge require $s>0$. This also validates the winding check. At the true central pose the reference point error is below $3\sqrt2/Q$, so linear interpolation to the rounded points changes any adjacent determinant by less than $10/Q$. The within-run determinants exceed $0.137\cdot10^{-4}$ and the bridges exceed $(256-50)/Q$. Both stay positive throughout this interpolation.

For each replacement the \proofref{Lower850/lower/multi.c}{multi-bridge verifier} recomputes all three terms, including the subtracted bridge. For an exact scaled coefficient $A$ formed from the rounded coordinate vectors, its integer rule satisfies
\[
 \left|\operatorname{trunc}\!\left(\frac{D_0\lfloor A\rfloor}{H}\right)
             -\frac{D_0 A}{H}\right|<1+\frac{D_0}{H}\le2 .
\]
Thus $75$ coefficients and three coordinate errors cost less than $150+69$ units. The extra deduction is $1024$ units per replacement, independent of the original bridge allowance.

\paragraph{Combining columns and eliminating signs.}
There are at most $64$ runs per column and at most $64$ ordinary or $96$ extended columns per leaf. The positive integer weights are below $2^{32}$. With total weight $W$, the first verifier accumulates the weighted polynomial in signed $128$-bit integers and divides by the least power $2^k\ge W$, rounding coefficients down. The constant needs no further allowance for its own rounding. Since each monomial has modulus at most one, the verifier deducts $p+\binom p2$ units from that constant for the other coefficients. This is $300$ or $406$ for $p=24$ or $28$ allocated variables. At most $18$ or $22$ are active because $D$ is fixed and $R_3$ cannot rotate. The aggregate before scaling has absolute coefficient sum below $2^{109}$ by the \proofref{Lower850/area/MULTI.zh.md}{term counts}. The sum of the downscaled absolute values is checked against $2^{61}$ before the rounding allowances, leaving the sign calculation within signed $64$-bit range.

Successive minimization in single coordinates takes a separately affine polynomial to a sign vector without increasing its value. For
$F=c+\sum g_i u_i+\sum_{i<j}H_{ij}u_i u_j$
we may stop whenever $c-\sum|g_i|-\sum_{i<j}|H_{ij}|$ suffices. Extend $H_{ij}$ symmetrically. If $|g_i|\ge\sum_{j\ne i}|H_{ij}|$, the sign opposite to $g_i$ minimizes in $u_i$ for every choice of the other signs. Either sign works when $g_i=0$ in this case. Otherwise both branches must be bounded. Substitution only updates the constant and the remaining linear coefficients. A nonnegative lower bound $b$ after scaling certifies
\[
  2Q\area(K)\ \ge\ \left\lfloor 2^k b/W\right\rfloor .
\]

\subsection{Coverage and the uniform numerator}

Each translation component is encoded as $l(2z-1)$ with $z\in[0,1]$ and the threshold $l$ given above, except that for $R_3$ we use $l=0.07$ and $z\in[-4/256,260/256]$. The latter gives $[-0.0721875,0.0721875]$, covering the remaining translations. Angles are encoded as $2\pi z/d$ on $[0,1]$ with $d=30,7,9,11$ or $1$ as appropriate. A cutoff on an interval $[a,b]$ uses the least possible absolute displacement $l\max\{0,2a-1,1-2b\}$ in each component, then adds the squares.

The \proofref{Lower850/lower/verify.py}{root checks} put all $55$ common boxes inside the shared domain. The first twelve have pairwise disjoint interiors and their volumes sum exactly to the domain volume, using endpoints on the $2^{-44}$ grid. Their union is closed. Any missed point would give a relatively open patch of positive volume, so these boxes cover the boundary as well. Each block appends the two complete additional pose boxes. Each bisection covers its parent by both closed children.

We prove by descending induction from block $54$ to block $0$ that any universal cover realizing the common placements of the block satisfies~\eqref{eq:lower-numerator}. Choose the two additional placements in $K$. A link requires the entire eight-dimensional projection of the current box to lie in the common box of a block with larger index. Keeping the four common images gives the induction hypothesis there, irrespective of the two additional images. The new block can choose its own. At unary nodes the extension or diagonal argument applies. Bisections combine the two child bounds. It remains to verify the terminal comparisons.

The original subdivision has $8{,}488{,}743$ bisections, $13{,}906$ links and $365$ cutoffs. Its $8{,}474{,}527$ area leaves carry $32{,}640{,}918$ columns. We compare integers with denominator $2Q$. Table~\ref{tab:leaves} distinguishes the original area leaves from their replacements.

\begin{table}[htb]
\centering
\caption{How the first traversal uses the original partition. Each
supplemental root replaces one original area leaf.}
\label{tab:leaves}
\begin{tabular}{@{}lr@{}}
\toprule
Disposition of original area leaves & Count\\
\midrule
Certified at the screening threshold $0.839083$ & $6{,}281{,}416$\\
Retained below that threshold at target $0.838850$ & $1{,}730{,}466$\\
Additional forward links & $101{,}619$\\
Roots of supplemental trees & $361{,}026$\\
\midrule
Terminals of the supplemental trees & Count\\
\midrule
Leaves using the multi-bridge rule (\code{B}) & $4{,}257{,}117$\\
New ordinary witnesses (\code{W}) & $548{,}824$\\
Original witnesses checked on smaller boxes (\code{D}) & $43{,}397$\\
Forward links & $25{,}524$\\
\bottomrule
\end{tabular}
\end{table}

The $361{,}026$ roots and $4{,}513{,}836$ bisections give $4{,}874{,}862$
terminals, $87.33\%$ of type \code{B}. The $26{,}671$ \code{T} and
$38{,}432$ \code{U} nodes are unary. In dimension 17, \code{W} and
\code{D} use the first 14 coordinates and links the first eight.
Both verifiers require exact exhaustion of all records.

The \proofref{Lower850/lower/original.json}{first verification record} gives a minimum numerator of $60\,445\,512\,796\,287\,150$ among retained leaves below the screening threshold, at block $46$, area leaf $163{,}969$. The supplemental minimum is $N$ at block $15$, area leaf $153{,}813$, supplemental depth $9$. Blocks are numbered from zero and original area leaves from one within each block. The screening and cutoff thresholds both exceed $N/(2Q)$.

A \proofref{Lower850/reviewer/direct.py}{second traversal} reads the original H8C data and the supplemental records directly. It shares the samples and geometric lemmas, reconstructs the boxes, uses a separate trigonometric enclosure and \proofref{Lower850/lower/second.c}{integer area calculation}, and eliminates signs on unscaled $128$-bit weighted coefficients. Without the first verifier's screening list or local bounds it proves the same $N$. Each original area leaf without a supplemental record must pass at $N$ or admit a verified forward link. The \proofref{Lower850/cap/LOWER-GEOMETRY-AUDIT.zh.md}{geometric audit} also checks the sample and chord inequalities independently.

This completes the induction. Since $10^6N-838850\cdot 2^{56}=275\,021\,886\,400$, the uniform conclusion is
\[
 \Lambda\ \ge\ \frac{60\,445\,512\,758\,990\,871}{2^{56}}
          \ >\ 0.83885000000381 .
\]

\input{sec_storage}

%% file: figures/bridges.tex
\begin{figure}[tb]
\centering
\begin{tikzpicture}[line cap=round,line join=round,font=\footnotesize\sffamily]
 \begin{scope}[shift={(.58,1.03)},scale=1.12]
  \coordinate (o) at (0,0);
  \coordinate (x) at (3,0);
  \coordinate (z) at (1.50,2.58);
  \coordinate (y) at (4.25,-.63);
  \coordinate (q) at ($(y)!.5!(z)$);
  \fill[sea!12] (o)--(x)--(z)--cycle;
  \fill[accent!20] (x)--(q)--(z)--cycle;
  \draw[quiet] (x)--(o)--(z);
  \draw[quiet,dashed] (x)--(z);
  \draw[quiet,densely dotted] (y)--(q);
  \draw[sea,line width=1.0pt] (x)--(q)--(z);
  \draw[sea!75] (o)--(q);
  \fill[ink] (o) circle (.034) node[below] {$0$};
  \fill[ink] (x) circle (.034) node[below] {$x$};
  \fill[ink] (z) circle (.034) node[above] {$z$};
  \fill[accent] (q) circle (.043) node[above right] {$y'$};
  \fill[accent] (y) circle (.043) node[right] {$y$};
  \node[quiet,anchor=east] at (4.58,2.35) {new edge};
  \draw[quiet,thin,->] (3.20,2.26) -- (2.18,1.86);
 \end{scope}
 \begin{scope}[shift={(10.45,2.45)}]
  \coordinate (o) at (0,0);
  \foreach \a/\b/\d/\f/\g in
      {6/52/1.84/1.49/2.06,52/113/1.49/1.94/1.54,113/164/1.94/2.28/2.68,
       164/218/2.28/2.03/1.85,218/263/2.03/1.46/2.08,263/309/1.46/2.2/1.90,
       309/366/2.2/1.84/2.52}{
    \pgfmathsetmacro{\midangle}{(\a+\b)/2}
    \fill[sea!10] (o)--(\a:\d)--(\b:\f)--cycle;
    \draw[quiet!60,thin] (o)--(\a:\d);
    \draw[quiet,dashed] (\a:\d)--(\b:\f);
    \ifnum\a=52
       \draw[sea,thick] (\a:\d)--(\b:\f);
    \else
     \ifnum\a=164
       \draw[sea,thick] (\a:\d)--(\b:\f);
     \else
       \fill[accent!21] (\a:\d)--(\midangle:\g)--(\b:\f)--cycle;
       \draw[sea,thick] (\a:\d)--(\midangle:\g)--(\b:\f);
       \fill[accent] (\midangle:\g) circle (.04);
     \fi
    \fi
    \fill[ink] (\a:\d) circle (.031);
  }
  \fill[ink] (o) circle (.034) node[below right,inner sep=2pt] {$0$};
 \end{scope}
 \node[ink] at (3.0,-.29) {\textbf{(a)} One bridge and its replacement};
 \node[ink] at (10.45,-.29) {\textbf{(b)} Several disjoint sectors};
\end{tikzpicture}
\caption{The seventh placement supplies new points. In (a) the sample $y$
is outside the angular sector, but its convex combination $y'$ is inside.
The shaded triangle shows the gain over the old bridge $xz$ in this
example. In (b) replacements use distinct sectors of a single fan.
The algebraic rule also allows a negative change of area.}
\label{fig:bridges}
\end{figure}

%% file: sec_storage.tex
\subsection{A lossless representation of the supplemental proof}\label{sec:storage}

We first reuse the original tree wherever possible. We then encode the
new witnesses without changing the proof or its arithmetic.

\paragraph{Storing only the changes.}
Number the original area leaves in traversal order within each block.
If both the old witness and the automatic link fail, read one new
subtree. Its key must equal the current leaf index. This check and
exact stream exhaustion prevent a missing or shifted row from supplying
evidence for another leaf. A bisection stores only the coordinate,
since the parent box fixes the midpoint. A \code{D} leaf reuses the old
witness. Nodes \code{T} and \code{U} specify a test or a slot. Only
$361{,}026$ of $8{,}474{,}527$ leaves ($4.26\%$) need new subtrees,
and $24$ of the $55$ streams are empty. These counts describe reuse.
We measure storage separately below.

\paragraph{Separating geometry from coefficients.}
In the released JSON, ordinary (\code{W}) and multiple-bridge
(\code{B}) witnesses contain hexadecimal column records. Weights often
change while vertex indices stay fixed. Interleaving the two breaks
repeated sequences that a compressor could otherwise exploit.

Supplement~P gives a reversible transformation, called LBC1. Split a
nonempty stream into frames of at most $2^{21}$ original bytes. A full
frame ends just after the last closing bracket in the available window.
The only such bracket in a witness token is its last character, so this
rule preserves every token. The encoder rejects a source containing a
zero byte. It copies the literal tree
syntax, replacing each complete \code{W} or \code{B} token by a zero
byte, its kind, its column count and the column lengths. The data
then occupy five streams within each frame.
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item The control stream contains the modified syntax, the numbers of
runs and replacements, and the weight residual specified below.
\item The geometry stream contains the original four-byte run records.
\item The bridge stream lists the indices of replaced bridges.
\item The sample stream stores the low and high bytes of the seventh
slot indices separately within each column.
\item The coefficient stream contains all but the last explicit weight
of each witness in their original order.
\end{enumerate}

For explicit unsigned 32-bit weights $w_1,\ldots,w_n$ the control
stream records the word
\[
       d=\left(\sum_{j=1}^{n}w_j-2^{31}\right)\bmod 2^{32}.
\]
This choice makes totals near $2^{31}$ inexpensive to encode. No
normalization identity is needed. The final weight is recovered as
$(2^{31}+d-\sum_{j<n}w_j)\bmod 2^{32}$. An ordinary one-column
witness has implicit weight one and uses neither a residual nor a
coefficient word.

Each stream is compressed separately with zlib at level 6. A frame
header contains six little-endian 32-bit lengths, the original length
and the five compressed lengths. Each group starts with a six-byte
signature. The arity and column lengths determine exactly how many
bytes to read from each stream. Interleaving them and rendering the
bytes in lower-case hexadecimal recovers each token. Induction over
the tokens then gives the original byte sequence. The implementation
checks stream exhaustion, decoded lengths and the SHA-256 digests of
the original members. The outer ZIP metadata need not coincide. The decoder can process
one frame at a time without holding a complete group in memory.

\input{storage_totals}

%% file: storage_totals.tex
\paragraph{What the encoding saves.}
Table~\ref{tab:storage} distinguishes the cost of distributing the proof
from the effect of changing the record layout. For the first comparison
we keep the original H8C file, which is already compressed. The compact
ZIP includes a decoder and an index. The total decrease is
$176{,}976{,}718$ bytes ($18.53\%$). The $55$ supplemental streams alone
decrease by $28.69\%$.

\begin{table}[htb]
\centering
\caption{Storage in bytes. The upper panel counts complete ZIP archives.
The lower panel measures the same $6{,}472{,}128{,}039$ source bytes on
identical frame boundaries.}
\label{tab:storage}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Archive component & Release & Compact copy\\
\midrule
Original H8C certificate & $338\,241\,583$ & $338\,241\,583$\\
Supplemental streams & $616\,877\,469$ & $439\,886\,700$\\
Other files and ZIP overhead & $220\,398$ & $234\,449$\\
\midrule
\textbf{Complete archive} & $\mathbf{955\,339\,450}$ & $\mathbf{778\,362\,732}$\\
\midrule
Layout at fixed compression settings & Bytes & Saving vs.\ JSON\\
\midrule
Unmodified JSON & $618\,397\,692$ & \textemdash\\
Binary records in original order & $522\,298\,028$ & $15.54\%$\\
Five streams (LBC1) & $439\,886\,700$ & $28.87\%$\\
\bottomrule
\end{tabular}
\end{table}

For the second comparison, \code{paired.py} uses Python~3.12.0 and
zlib~1.2.13 at level~6 on all $3{,}104$ frames. Each control starts
a fresh compressor on each frame. The binary control replaces a witness
by a zero byte, a tag, a four-byte length and the binary payload in
the original order. Neither control is charged for outer framing.
LBC1 includes $74{,}826$ bytes of signatures and frame headers.
Compared with the binary control, separating the fields and recording
weight residuals saves a further $15.78\%$.

The five compressed streams occupy $43{,}739{,}466$ bytes for control,
$104{,}267{,}369$ for runs, $62{,}451{,}833$ for bridges,
$123{,}172{,}670$ for sample indices and $106{,}180{,}536$ for weights.
We compared all $143$ decoded files byte for byte with the release
and checked each length and digest. This accounts for all
$6{,}810{,}891{,}419$ original bytes. The original mathematical verifiers
can therefore use the restored files without modification.

%% file: sec_hex_barrier.tex
\section{A lower bound inside a regular hexagon}\label{sec:hexbarrier}

We prove Theorem~\ref{thm:hex-barrier} under the hypothesis that a single
regular hexagon of opposite-side distance one contains the whole convex
universal cover $K$. Choose coordinates in which
\[
 u=(1,0),\quad v=(1/2,\sqrt3/2),\quad w=v-u,\quad
 \cH=\{x\in\R^2\mid |a\cdot x|\le 1/2\text{ for }a=u,v,w\}.
\]
Write $T_\alpha$ for rotation through $\alpha$, $\ell=\pi/3$,
$\rho_j=T_{j\ell}$, and $\mathcal J(x,y)=(-x,y)$.
The disk of diameter one has a copy in $K$. Its centre has zero projection
on both $u$ and $v$, so $D=\overline B(0,1/2)\subseteq K$.

There is also a general reason why the rational polygons of
Section~\ref{sec:upper} are outside this class. Suppose a polygon with
rational edge normals lies in such a hexagon and contains a disk of
diameter one. In the rational coordinate system, allow the hexagon
to have arbitrary orientation. Each side of the hexagon would
support the polygon at its point of tangency to the inscribed disk.
Every supporting line of the polygon there must also support the disk,
which has a unique tangent there. Thus each of the six lines must contain
a polygon edge. For rational normals $a,b$ to two consecutive such lines,
$\lvert\det(a,b)/(a\cdot b)\rvert$ would equal $\sqrt3$, an impossibility.
Accordingly the bound below applies to a restricted class of covers.

\subsection{Placements of regular Reuleaux polygons}

For a compact body $P$ write $h_P(t)$ for its support in direction
$e(t)=(\cos t,\sin t)$. If $P$ has constant width one, a translate of
$T_{-t}P$ lies in $\cH$ exactly when
\begin{equation}\label{eq:hex-balance}
 h_P(t)+h_P(t+2\pi/3)+h_P(t-2\pi/3)=3/2.
\end{equation}
Indeed, the widths force contact with all six sides. The normals
$u,w,-v$ sum to zero, so the translation cancels in the sum.
Conversely, two contact equations determine the translation uniquely,
the third follows from \eqref{eq:hex-balance}, and the opposite contacts
follow from the widths. For this section we orient $R_n$ with one
vertex on the positive vertical axis, a quarter-turn from the convention
of Section~\ref{sec:lower}.

\begin{lemma}\label{lem:reuleaux-hex}
For odd $n\ge3$ put $z=\pi/(2n)$ and $r=1/(2\cos z)$. Let $R_n$ be the
intersection of the closed unit disks centred at
$p_j=r e(\pi/2+2\pi j/n)$, $0\le j<n$. It has constant width one.
The values of $t$ for which a translate of $T_{-t}R_n$ fits in $\cH$ form
the lattice $\frac{\pi\gcd(n,6)}{3n}\Z$. Every isometric copy in $\cH$
is a rotation $\rho_j$ of the uniquely translated copy at $t=0$.
\end{lemma}

\begin{proof}
At a fixed centre $p$, the chord to another centre makes a signed
angle $\beta$ with the inward radius, where
$z\le|\beta|\le\pi/2-2z$. Its length $2r\cos\beta$ is at most one.
If a unit vector $e$ makes an angle $\eta$ with the same radius and
$|\eta|\le z$, then
\[
 \frac{\cos(\eta-\beta)}{\cos\beta}
 \ge \cos z-\cot(2z)\sin z=r.
\]
Expanding the squared distances shows that $p+e$ belongs to every
disk, so it attains the support in direction $e$. The two most distant
centres from $p$ give active disk normals at $p$ making angles $\pm z$
with the outward radius. Their cone contains $-e$, so $p$ attains the
opposite support. The width is therefore one on this interval of
directions. Since $n$ is odd, the vertex and arc intervals alternate
around the circle and cover it.

With $\phi_k=\pi/2+k\pi/n$, the preceding calculation gives
\[
 f(t)=h_{R_n}(t)-\tfrac12
   =\frac{(-1)^k}{2}\left(\frac{\cos(t-\phi_k)}{\cos z}-1\right)
       \qquad (|t-\phi_k|\le z).
\]
Hence $f(t+2z)=-f(t)$ and its zeros are $2z\Z$. Write $F$ for the sum
of the three translates of $f$ in \eqref{eq:hex-balance}. If $3\mid n$
then $F=3f$. Otherwise the two shifts are $\pm4z/3$ modulo $4z$.
Thus $F$ has period $4z/3$ and changes sign under a shift of $2z/3$.
For $0\le t\le2z/3$ we may use centres $z,z,-z$ for the arguments
$t,t+4z/3,t-4z/3$, with signs $\sigma,\sigma,-\sigma$. Since
$2\cos(2z/3)-1=\cos z/\cos(z/3)$, addition of the three terms gives
\[
 F(t)=\frac{\sigma}{2}
     \left(\frac{\cos(t-z/3)}{\cos(z/3)}-1\right).
\]
Only the endpoints are zeros. In the two cases the zero sets are
$2z\Z$ and $(2z/3)\Z$, respectively. Each is precisely the group
generated by $\ell$ and $2\pi/n$ for the corresponding $n$.
The latter angle is a symmetry of $R_n$, as is $\mathcal J$. This absorbs
reflections, and uniqueness of translation proves the claim.
\end{proof}

\paragraph{The common core.}
Point coordinates in Supplement~H use the map
$L(x,y)=(x,\sqrt3\,y)/Q$ with $Q=6\cdot10^{10}$.
After a rotation $\rho_j$ of the entire cover we may assume by
Lemma~\ref{lem:reuleaux-hex} that it contains the Reuleaux triangle
with vertices
\[
 L(Q/2,Q/6),\qquad L(-Q/2,Q/6),\qquad L(0,-Q/3).
\]
Denote their convex hull by $\Delta$. The core consists of these
vertices and samples of the triangle and disk, closed under $\rho_2$,
with the triangle samples also reflected by $\mathcal J$. Disk membership is
$4(x^2+3y^2)\le Q^2$, and membership in the Reuleaux triangle follows
by checking distances to its three vertices. In these coordinates
$\rho_1$ acts by $(x,y)\mapsto((x-3y)/2,(x+y)/2)$. Starting with even
coordinates makes all six rotations integral, since the resulting
coordinates always have the same parity.

\paragraph{Regular tests.}
For $n=5,7,9,11,13,15,19$ we require a copy of the entire $R_n$.
The lemma applies to this copy before we pass to a finite sample.
At $t=0$ the required translation is $(0,-2f(\pi/3)/\sqrt3)$, by the
$u,v$ contacts. It vanishes for $3\mid n$. Otherwise at $\pi/3$ the
nearest $\phi_k$ has $k=-\lfloor(n+3)/6\rfloor$ and offset of magnitude
$z/3$. This determines all the translated disk centres.

To check the samples by rational arithmetic one verifier encloses $\pi$
using 22 terms of each arctangent in Machin's formula and the first
omitted terms. It brackets $\sqrt3$ at spacing $2^{-128}$. For sine
and cosine it reduces the argument to $[-\pi,\pi]$, evaluates the
Maclaurin polynomial through degree 44 at the midpoint $x$ of the
argument interval, and adds $|x|^{45}/45!$ and the argument radius to the error.
For each centre the resulting intervals in $L$-coordinates lie strictly
within one unit per coordinate of an integer pair $(a,b)$. The physical error is less than $2/Q$. The test
$(x-a)^2+3(y-b)^2<(Q-2)^2$ for every sample and every centre therefore
suffices. Each regular test contributes six rotated sets of witnesses.

\subsection{Finite tests and exclusion of angles}

The remaining tests are finite sets $P$. For each pair of their points
the squared difference in lattice coordinates satisfies
$(\Delta x)^2+3(\Delta y)^2\le Q^2$. Write $P_\varepsilon=\mathcal J^\varepsilon P$
for $\varepsilon=0,1$. Every isometric copy of $P$ in $K$ can be written
\begin{equation}\label{eq:hex-fold}
 G(T_{-\theta}P_\delta+b),\qquad
 G=\rho_j\mathcal J^\sigma,\quad 0\le\theta\le\pi/6.
\end{equation}
Indeed, in $T_\alpha P_\varepsilon+b'$ write
$\alpha=j\ell\pm\theta$. For the minus sign take $\sigma=0$ and
$\delta=\varepsilon$. For the plus sign use $\mathcal J T_{-\theta}=T_\theta\mathcal J$
and take $\sigma=1$ and $\delta=1-\varepsilon$. In both cases
$b=G^{-1}b'$. The folded copy $T_{-\theta}P_\delta+b$ lies in $\cH$
because $G$ preserves $\cH$. Membership in $K$ will be used only after
restoring $G$.

For $1{,}519$ tests (tag $0$) we check $\mathcal J P=P$. For $313$ tests
(tag $-2$) we check both $P_0$ and $P_1$ separately. In each case the
reference set has support $1/2$ at each of the six face normals.
The certificate excludes $0<\theta\le\pi/6$ as described below.
At $\theta=0$ the contacts force $b=0$. Thus the full list consists of
the six $\rho_jP$ for tag $0$ and the twelve $\rho_jP_\varepsilon$
for tag $-2$, since the exterior reflection in \eqref{eq:hex-fold}
only permutes the two choices.

For each of the two triples $\pm(u,-v,w)$ the sum of the supports of
$T_{-\theta}P_\delta$ must be at most $3/2$, since translation cancels.
Put $\theta(t)=2\arctan(\sqrt3\,t)$ and $T=1548/10000$.
The range $0\le t\le T$ includes the whole folded angle range, since
$\tan(\pi/12)/\sqrt3=2/\sqrt3-1<T$.
For $a=(p,\sqrt3\,q)/2$ and $L(x,y)\in P_\delta$ set
$c=px+3qy$ and $f=3(py-qx)$. Then
\[
 2Q\,a\cdot T_{-\theta(t)}L(x,y)
      =\frac{(1-3t^2)c+2tf}{1+3t^2}.
\]
Choose one point per normal of a triple, and let $C,F$ sum the three
values of $c,f$, respectively. The chosen projections alone rule out
the placement if
\begin{equation}\label{eq:hex-exclude}
 (C-3Q)+2Ft-3(C+3Q)t^2>0.
\end{equation}
One verifier chooses maximizers at the midpoint of a subinterval and
keeps these points fixed for the endpoint checks. For $C\ge-3Q$ the
quadratic is concave. Strict positivity at both ends suffices, and
subdivision by bisection permits a fresh choice on either half.
For tags $0,-2$ the first subinterval starts at zero, where equality
is necessary. A nonnegative value there and a positive value at the
right endpoint give strict positivity everywhere else in that
subinterval. This treats angles arbitrarily close to zero.

Four further tests (tag $-1$) satisfy $\mathcal J P=P$ and retain the following
closed windows for $t$. The table gives zero-based indices in
\code{proof.json} and endpoints multiplied by $S=10^{12}$.
\begin{center}
\begin{tabular}{rrll}
\toprule
Index & Points & First window & Second window \\
\midrule
92  & 458 & $[0,120000]$  & $[32992546746,32992786746]$ \\
489 & 70  & $[0,295257]$  & \\
490 & 72  & $[0,295257]$  & \\
491 & 114 & $[0,1181030]$ & $[46999985503,47000576018]$ \\
\bottomrule
\end{tabular}
\end{center}
The verifier proves strict exclusion on each gap of positive length,
including both endpoints of the gap and any initial or terminal gap
in $[0,T]$. No equality exception at zero is available for a gap.
Consequently every feasible folded angle belongs to a retained window.
The windows may include infeasible angles.

A second verifier constructs the upper envelopes of the affine
functions $c+sf$ with $s=2t/(1-3t^2)$, strictly increasing on this
domain. Each envelope gives a support multiplied by $2Q\sqrt{1+3s^2}$.
For the discrete cases it finds a triple whose sum exceeds
$3Q\sqrt{1+3s^2}$ at every nonzero breakpoint and the right endpoint,
allowing equality at zero. For the gaps it takes the larger of the
two sums, adding their crossings to the breakpoints and testing both
gap endpoints strictly. Between successive cuts the left side is
affine and the right side convex. All cuts are rational, and comparison
requires only a sign test followed by squaring. This calculation uses
none of the midpoint choices in \eqref{eq:hex-exclude}.

\subsection{A common set of witnesses for a closed window}

Fix one window $[l/S,r/S]$. Set $t_0=(l+r)/(2S)$ if $l>0$ and
$t_0=0$ otherwise. For $a=u,v$, let $M_a,m_a$ be the extreme projections
of $T_{-\theta(t_0)}P$, and put $w_a=M_a-m_a$ and
$w_0=\min(w_u,w_v)$. Define $b_0$ by
\[
 a\cdot b_0=-(M_a+m_a)/2\qquad(a=u,v).
\]
These equations centre two projections and can be solved over the
rationals in lattice coordinates. Feasibility at $t_0$ is unnecessary.

Every point of these four tests has norm less than $0.58$ by direct
verification. Since $|\theta'(t)|\le2\sqrt3<4$, changing $t_0$ to any
$t$ in the window moves each untranslated point by at most $d$, where
\[
 d=d_0/Q,\qquad
 d_0=\left\lceil4Q\max\{t_0-l/S,r/S-t_0\}\right\rceil .
\]
For any feasible folded translation $b$, the actual extreme projections
before translation differ from $M_a,m_a$ by at most $d$. Thus
\[
 -1/2-m_a-d\le a\cdot b\le1/2-M_a+d,\qquad
 |a\cdot(b-b_0)|\le d+(1-w_a)/2.
\]
If $u\cdot z=A$ and $v\cdot z=B$, then
$\|z\|^2=4(A^2+B^2-AB)/3\le4\max(|A|,|B|)^2$.
It follows that $\|b-b_0\|\le2d+1-w_0$. For corresponding points
$p$ and $p_0$ after the actual and nominal translations we obtain
\[
 \|p-p_0\|\le3d+1-w_0\le E/Q,\qquad
 E=3d_0+Q-\lfloor Qw_0\rfloor.
\]

Set $\lambda=2(E+6)/Q$, checked to lie in $(0,1/20)$. Truncate each
lattice coordinate of $(1-\lambda)p_0$ towards zero to an even integer,
giving a point $q$ with physical rounding error less than
$\sqrt{2^2+3\cdot2^2}/Q=4/Q$. Then
\[
 \|q-(1-\lambda)p\|
 \le (1-\lambda)E/Q+4/Q < \lambda/2.
\]
Restoring the isometry from \eqref{eq:hex-fold}, we have $Gp\in K$
and $GD=D$. Convexity gives $Gq\in(1-\lambda)Gp+\lambda D\subseteq K$.
The same $G$ works simultaneously for every point of the window's
witness set. The six windows give eight sets before the six rotations
are applied, counting a reflected set separately unless it coincides
exactly with its original. The largest values of $E$ and $Q\lambda$
are $851544$ and $1703100$, respectively.

\subsection{Branching and the area comparison}

\begin{proof}[Proof of Theorem~\ref{thm:hex-barrier}]
Each of the $1{,}843$ tests now has a finite list of witness sets.
For every normalized cover $K$ and each test, at least one whole set
on that test's list lies in $K$. The certificate in Supplement~H is
a finite tree. Each internal node specifies a test index and one child
per list entry, subject to the following reduction at the root.

Within each block of six rotations at the root we keep only $j=0,1$.
A rotation of the entire cover by $0,2\ell$ or $4\ell$ brings any
entry to one of these representatives while preserving $\cH$, the
common core and the area. We make this choice once. At every subsequent
node all entries are required, including both reflection choices when
present. The verifiers generate the lists and check the number of
children against the required indices in order.

Fix a cover and follow a compatible root entry. If the cover contains
the core and all sets on the path so far, universality supplies a copy
of the next test chosen at that node. Its list therefore supplies
a child preserving the same inclusion. This induction reaches a leaf
whose accumulated points all lie in the fixed cover. Other leaves may
be unrealizable. It suffices to bound the area of the convex hull at
every leaf.

One verifier builds the hull by monotone chains, checks that successive
vertices have positive determinant and wind once around the origin,
and sums those determinants in lattice coordinates. The other uses the three sides of $\Delta$, which cut
off three corners of $\cH$ with disjoint interiors. Each side line
meets $\cH$ in exactly that side segment. In clipping the hull to the
outer half-plane, every new intersection point thus belongs to the
segment already in the hull. The clipped polygon is the hull of the
two endpoints and the exterior points. After a rotation by a multiple
of $2\ell$, the segment is horizontal at lattice height $Q/6$. For its
upper chain $(x_i,y_i)$, in increasing order of $x_i$, the contribution
to twice the lattice area is
\[
 \sum_i(x_{i+1}-x_i)(y_i+y_{i+1}-Q/3).
\]
Adding the three contributions to $Q^2/2$ for $\Delta$ gives the same
integer $I$ as the full hull calculation.

Both traversals of \code{proof.json} give $55{,}358$ internal nodes,
$375{,}121$ leaves and minimum $I_*=3\,508\,733\,100\,535\,515\,189\,222$.
The determinant of $L$ is $\sqrt3/Q^2$. Since $I_*>0$ and
\[
 3(10^{15}I_*)^2>(2Q^2\cdot844070000045304)^2,
\]
the compatible leaf gives
$\area(K)\ge\sqrt3\,I_* /(2Q^2)>0.844070000045304$.
\end{proof}

\paragraph{Reproduction.}
Supplement~H contains the tree, both verification programs and their
recorded results. From \code{H/} run
\code{python -B -I -S -X utf8 -W error verify.py}
with Python 3.11 or later and its standard library. The two checks
share the test data and the geometric reductions above. Their angle
exclusions and area calculations use separate implementations.
The acceptance tests use integer arithmetic and rational enclosures.
The recorded run also accepts five positive controls and detects all
fifteen deliberately corrupted examples.

%% file: sec_nonhex.tex
\section{A test outside the hexagonal class}\label{sec:nonhex}

Theorem~\ref{thm:hex-barrier} singles out a necessary step towards an
area below $0.844070$. We give an example showing why leaving the
hexagon and passing a large collection of tests can still be insufficient.
In this section \emph{every} lower bound assumes that a specified polygon
is retained. None is a lower bound for $\Lambda$.

\subsection{The cost of retaining a polygon}

For a convex polygon $P$ and compact tests $S_1,\ldots,S_m$, write
\[
 M_P(S_1,\ldots,S_m)=
 \inf_{g_1,\ldots,g_m}
 \area\!\left(\conv\!\left(P\cup\bigcup_{j=1}^m g_j S_j\right)\right),
\]
where the $g_j$ are arbitrary independent isometries. A universal cover
containing $P$ must have at least this area. The next inequality lets
several tests contribute without counting an edge twice.

\begin{lemma}[Weighted support bound]\label{lem:mixed}
Let $v_i$ be the counterclockwise vertices of $P$, indexed cyclically.
For $e_i=v_{i+1}-v_i$ put $n_i=(e_{iy},-e_{ix})$ and $b_i=n_i\cdot v_i$.
Suppose a compact convex set $C$ contains $P$ and $O_jS_j+t_j$ for
$O_j\in O(2)$. Choose $p_{ij}\in S_j$ and $w_{ij}\ge0$ with
\[
  \sum_j w_{ij}\le 1\quad\text{for each }i,\qquad
  \sum_i w_{ij}n_i=0\quad\text{for each }j.
\]
Then
\begin{equation}\label{eq:mixed}
 \area(C)\ge\area(P)+\tfrac12
      \sum_{i,j} w_{ij}\bigl(n_i\cdot O_jp_{ij}-b_i\bigr).
\end{equation}
\end{lemma}

\begin{proof}
It suffices to replace $C$ by the polygon spanned by $P$ and the
finitely many chosen images. For polygons write
$\mathcal M(P,C)=\frac12\sum_i h_C(n_i)$. The normals carry the
edge lengths. This expression is symmetric. Indeed, for support functions
on the unit circle, $h_P''=-h_P$ between edge normals, and $h_P'$ jumps
by the edge length at each normal. Integration by parts gives
\[
  2\mathcal M(P,C)=\int_0^{2\pi}(h_Ph_C-h_P'h_C')\,d\theta .
\]
By the polygon area formula and monotonicity in the second argument,
$\area(C)=\mathcal M(C,C)\ge\mathcal M(C,P)=\mathcal M(P,C)$.
Subtracting $\mathcal M(P,P)$ leaves half the sum of the nonnegative
increments $h_C(n_i)-b_i$. Each increment dominates every corresponding
point projection minus $b_i$, hence also their weighted sum at that
edge. The vector identities cancel $t_j$ separately for each test.
\end{proof}

\subsection{An arc that the cusps miss}

Let $F$ be the convex hull of the $162$ vertices in
\code{round3-seed.json} of Supplement~V, with decimals interpreted as
rationals. Its area is less than $0.844067536$ and its minimum width
exceeds $1.004521$. It passes the $24$ tests of Section~\ref{sec:lower}
and the $1{,}843$ tests used after the core in Section~\ref{sec:hexbarrier}.
For each regular Reuleaux polygon the test uses the entire
constant-width body. The other hexagon tests use finite point sets.
Yet one further test forces a retained cover past the upper bound
in Theorem~\ref{thm:twosided}.

\begin{proposition}\label{prop:retained}
For the fifteen-point set $S$ in Table~\ref{tab:channel}, of diameter
less than one, we have
\[
 M_F(S)>0.8440772328 .
\]
All seven cusps of a constant-width body containing $S$ can be placed
strictly inside $F$.
\end{proposition}

\begin{table}[tb]
\centering
\caption{The test $S$ (\code{channel15}). Divide both entries of each
pair by $10^{14}$ and include both signs of the first coordinate.
The point with first coordinate zero occurs once.}\label{tab:channel}
\small
\begin{tabular}{@{}rr@{\qquad\qquad}rr@{}}
\toprule
$|x|$ & $y$ & $|x|$ & $y$\\
\midrule
49999999999850 & 0               &48875426521618 & $-14954933304359$\\
40325279999879 & $-42910881987097$ &46456477380785 & $-26384616185556$\\
16509479999950 & 39367973472260    &30012015278075 & $-49151801024948$\\
0              & $-59259796806050$ &48357253716464 & $-18051333505441$\\
\bottomrule
\end{tabular}
\end{table}

\input{figures/midarc}

\begin{proof}[Proof with Supplement V]
Direct comparison of the $105$ pairs in the table gives
\[
   \diam(S)^2=9999999999940055038096032361/10^{28}<1 .
\]
For the parent body put $x=.9032528$, $y=.5683476$, $z=1/2-x+y$ and
$e(s)=(\cos s,\sin s)$. Subdivide $[0,\pi]$ at the angles
\[
 (\alpha_i)_{i=0}^7=(0,\arccos x,\arccos y,\arccos z,
    \pi-\arccos z,\pi-\arccos y,\pi-\arccos x,\pi).
\]
Starting with $c_{-1}=(-1/2,0)$, set
$c_i=c_{i-1}+(-1)^i e(\alpha_i)$ for $0\le i\le6$. The relation
$1-2x+2y-2z=0$ gives $c_6=c_{-1}$. For
$\alpha_i+j\pi\le s\le\alpha_{i+1}+j\pi$ put
\[
 h(s)=c_i\cdot e(s)+((i+j)\bmod 2).
\]
The pieces agree to first order. The curve $h e+h'e'$ has derivative
$(h+h'')e'$ on each piece, with $h+h''$ equal to zero or one. Its
projection onto $e(t)$ therefore attains its maximum at $s=t$.
Thus $h$ is its convex hull's support function, and
$h(s)+h(s+\pi)=1$. This hull equals the intersection of the seven
closed unit disks centred at the $c_i$. Each smooth arc is supported
by one disk and each cusp by the two adjacent disks, whose normals
span its normal cone.

The disk inequalities for $S$ and all cusp projections are checked
by rational enclosures of the three sines, using integer square roots.
A placement of the cusps is given by rotation through
$3\pi/2+2\arctan(.205583921021066)$ and translation by
$(.070027146549090,.048405033759123)$. Figure~\ref{fig:midarc}
shows the resulting loss at an interior point of an arc.

For the area estimate the vertical symmetry of $S$ absorbs reflection.
The certificate in \code{holdouts-proof.json} covers the possible
rotation angles by $61$ cells. On each subinterval a choice of indices
and weights in Lemma~\ref{lem:mixed} gives a lower estimate of the form
$A\cos\theta+B\sin\theta+C$. The nonconstant part is positive at
the two endpoints. On an interval of length less than $\pi$ it is a
linear combination of its endpoint values with nonnegative sine
interpolation coefficients whose sum is at least one. It suffices to use the smaller of the two endpoint values.

At the minimizing switch the two relevant bounds coincide. The checker
intersects their line of equality with the unit circle and compares
the two possible roots in a quadratic extension of $\Q$. It splits
the cell there, using one bound on either side. The minimum certified
area, rounded down to $26$ decimal places, is
$0.84407723284726634408971156$.
The check in \code{pair43.py}, using \code{minimum.py}, also constructs
a placement attaining the algebraic value. Only the lower estimate
is needed here.
\end{proof}

Appendix~\ref{app:four} gives a sufficient criterion for covering all
sets of at most four points. Appendix~\ref{app:experiments} records
the earlier polygon from which $F$ was obtained and the effects of
requiring many independent tests at once.

%% file: figures/midarc.tex
\begin{figure}[tb]
\centering
\begin{tikzpicture}[font=\footnotesize\sffamily,line cap=round,line join=round]
 \begin{scope}[shift={(3.12,2.32)}]
  \filldraw[fill=sea!9,draw=sea,line width=.85pt] (-2.23915,1.04120)--(-2.23904,1.04005)--(-2.23882,1.03773)--(-2.23860,1.03542)--
(-2.23838,1.03311)--(-2.23816,1.03079)--(-2.23793,1.02848)--(-2.23771,1.02617)--
(-2.23748,1.02385)--(-2.23725,1.02154)--(-2.23703,1.01923)--(-2.23680,1.01692)--
(-2.23656,1.01460)--(-2.23633,1.01229)--(-2.23610,1.00998)--(-2.23586,1.00767)--
(-2.23563,1.00535)--(-2.23539,1.00304)--(-2.23515,1.00073)--(-2.23491,0.99842)--
(-2.23467,0.99611)--(-2.23442,0.99380)--(-2.23418,0.99149)--(-2.23393,0.98917)--
(-2.23369,0.98686)--(-2.23344,0.98455)--(-2.23319,0.98224)--(-2.23294,0.97993)--
(-2.23268,0.97762)--(-2.23243,0.97531)--(-2.23218,0.97300)--(-2.23192,0.97069)--
(-2.23166,0.96838)--(-2.23140,0.96607)--(-2.23114,0.96376)--(-2.23088,0.96145)--
(-2.23062,0.95914)--(-2.23036,0.95684)--(-2.23009,0.95453)--(-2.22983,0.95222)--
(-2.22956,0.94991)--(-2.22929,0.94760)--(-2.18027,0.52695)--(-2.13377,0.16318)--
(-2.02960,-0.49613)--(-1.97715,-0.78532)--(-1.97679,-0.78583)--(-1.55944,-1.39654)--
(-1.41210,-1.53181)--(-1.18798,-1.73399)--(-1.18626,-1.73554)--(-1.18453,-1.73710)--
(-1.17510,-1.74559)--(-1.17480,-1.74587)--(-1.13560,-1.78068)--(-1.04364,-1.85887)--
(-0.92059,-1.93391)--(-0.73198,-2.03513)--(0.16265,-2.34316)--(1.09135,-1.78156)--
(1.38328,-1.59993)--(1.62599,-1.43306)--(1.74498,-1.21599)--(1.74532,-1.21530)--
(1.82411,-1.03311)--(1.87877,-0.90176)--(1.94991,-0.71053)--(1.95016,-0.70980)--
(1.97375,-0.64131)--(2.11024,-0.20578)--(2.11225,-0.07866)--(2.09896,0.04059)--
(1.89269,1.42904)--(1.89164,1.42953)--(1.88952,1.43050)--(1.88741,1.43146)--
(1.88530,1.43243)--(1.88318,1.43339)--(1.88107,1.43435)--(1.87895,1.43532)--
(1.87684,1.43628)--(1.87472,1.43724)--(1.87260,1.43819)--(1.10479,1.78534)--
(0.60844,2.00160)--(0.23284,2.07986)--(-0.05425,2.12962)--(-0.09180,2.13598)--
(-0.25518,2.16247)--(-0.25845,2.16300)--(-0.26173,2.16353)--(-0.26500,2.16405)--
(-0.28010,2.16647)--(-0.29778,2.16916)--(-0.30106,2.16966)--(-0.30434,2.17015)--
(-0.30762,2.17064)--(-0.31091,2.17113)--(-0.31419,2.17162)--(-0.31747,2.17210)--
(-0.32075,2.17258)--(-0.32404,2.17306)--(-0.32732,2.17354)--(-0.33060,2.17401)--
(-0.33389,2.17448)--(-0.33717,2.17495)--(-0.34046,2.17541)--(-0.34374,2.17587)--
(-0.34703,2.17633)--(-0.35031,2.17679)--(-0.35360,2.17725)--(-0.35688,2.17770)--
(-0.36017,2.17815)--(-0.36346,2.17859)--(-0.36675,2.17904)--(-0.37003,2.17948)--
(-0.37332,2.17992)--(-0.37661,2.18035)--(-0.37990,2.18079)--(-0.38319,2.18122)--
(-0.38648,2.18165)--(-0.38977,2.18207)--(-0.39306,2.18250)--(-0.39635,2.18292)--
(-0.39964,2.18333)--(-0.40293,2.18375)--(-0.40623,2.18416)--(-0.40787,2.18437)--
(-0.40934,2.18359)--(-0.41226,2.18202)--(-0.41519,2.18046)--(-0.41811,2.17889)--
(-0.42103,2.17732)--(-0.66637,2.04554)--(-1.37848,1.60340)--(-2.12714,1.11819)--
(-2.15985,1.09610)--(-2.16178,1.09480)--(-2.16370,1.09350)--(-2.16563,1.09220)--
(-2.16755,1.09089)--(-2.16947,1.08959)--(-2.17140,1.08828)--(-2.17332,1.08697)--
(-2.17524,1.08566)--(-2.17716,1.08435)--(-2.17908,1.08304)--(-2.18099,1.08173)--
(-2.18291,1.08042)--(-2.18483,1.07910)--(-2.18675,1.07779)--(-2.18866,1.07647)--
(-2.19058,1.07516)--(-2.19249,1.07384)--(-2.19440,1.07252)--(-2.19631,1.07120)--
(-2.19823,1.06988)--(-2.20014,1.06855)--(-2.20205,1.06723)--(-2.20396,1.06590)--
(-2.20587,1.06458)--(-2.23917,1.04142) --cycle;
  \draw[accent,line width=.8pt] (-2.08112,-0.02017)--(-2.07611,-0.09586)--(-2.06973,-0.17143)--(-2.06196,-0.24688)--
(-2.05281,-0.32218)--(-2.04229,-0.39729)--(-2.03040,-0.47220)--(-2.01715,-0.54688)--
(-2.00253,-0.62131)--(-1.98655,-0.69545)--(-1.96922,-0.76929)--(-1.96922,-0.76929)--
(-1.92762,-0.83271)--(-1.88487,-0.89537)--(-1.84098,-0.95723)--(-1.79597,-1.01827)--
(-1.74985,-1.07849)--(-1.70263,-1.13785)--(-1.65434,-1.19634)--(-1.60499,-1.25393)--
(-1.55460,-1.31062)--(-1.50318,-1.36637)--(-1.45074,-1.42118)--(-1.39732,-1.47502)--
(-1.34292,-1.52787)--(-1.28756,-1.57972)--(-1.23126,-1.63055)--(-1.17405,-1.68034)--
(-1.11593,-1.72908)--(-1.05694,-1.77675)--(-0.99708,-1.82333)--(-0.93638,-1.86881)--
(-0.87486,-1.91317)--(-0.81254,-1.95640)--(-0.74944,-1.99849)--(-0.68558,-2.03941)--
(-0.68558,-2.03941)--(-0.60892,-2.04162)--(-0.53224,-2.04240)--(-0.45555,-2.04177)--
(-0.37889,-2.03973)--(-0.30228,-2.03626)--(-0.22574,-2.03139)--(-0.14931,-2.02510)--
(-0.07301,-2.01739)--(0.00313,-2.00828)--(0.07910,-1.99777)--(0.15485,-1.98585)--
(0.23038,-1.97253)--(0.30564,-1.95782)--(0.38062,-1.94172)--(0.45529,-1.92424)--
(0.52962,-1.90539)--(0.60360,-1.88516)--(0.67718,-1.86357)--(0.75036,-1.84062)--
(0.82310,-1.81632)--(0.89537,-1.79069)--(0.96716,-1.76372)--(1.03844,-1.73543)--
(1.10919,-1.70583)--(1.10919,-1.70583)--(1.16817,-1.63733)--(1.22565,-1.56756)--
(1.28160,-1.49655)--(1.33598,-1.42434)--(1.38878,-1.35097)--(1.43997,-1.27646)--
(1.48953,-1.20086)--(1.53742,-1.12419)--(1.58364,-1.04650)--(1.62815,-0.96782)--
(1.67093,-0.88819)--(1.71198,-0.80764)--(1.75125,-0.72622)--(1.78875,-0.64397)--
(1.82444,-0.56091)--(1.85832,-0.47710)--(1.89037,-0.39258)--(1.92056,-0.30737)--
(1.94889,-0.22153)--(1.97535,-0.13509)--(1.99991,-0.04809)--(2.02258,0.03942)--
(2.04333,0.12740)--(2.06217,0.21582)--(2.06217,0.21582)--(2.04817,0.27144)--
(2.03340,0.32686)--(2.01787,0.38208)--(2.00157,0.43707)--(1.98452,0.49184)--
(1.96671,0.54636)--(1.94816,0.60063)--(1.92885,0.65464)--(1.90880,0.70838)--
(1.88800,0.76184)--(1.86647,0.81500)--(1.84421,0.86786)--(1.82122,0.92041)--
(1.79751,0.97263)--(1.77307,1.02453)--(1.74792,1.07608)--(1.72206,1.12727)--
(1.69550,1.17811)--(1.66823,1.22857)--(1.64027,1.27865)--(1.61162,1.32834)--
(1.58229,1.37763)--(1.55228,1.42651)--(1.52160,1.47497)--(1.52160,1.47497)--
(1.44452,1.52221)--(1.36644,1.56776)--(1.28739,1.61160)--(1.20739,1.65371)--
(1.12650,1.69407)--(1.04475,1.73265)--(0.96218,1.76945)--(0.87883,1.80443)--
(0.79473,1.83760)--(0.70994,1.86892)--(0.62448,1.89839)--(0.53839,1.92599)--
(0.45173,1.95171)--(0.36453,1.97553)--(0.27683,1.99745)--(0.18867,2.01746)--
(0.10010,2.03554)--(0.01116,2.05168)--(-0.07812,2.06589)--(-0.16768,2.07815)--
(-0.25749,2.08845)--(-0.34750,2.09680)--(-0.43767,2.10318)--(-0.52796,2.10759)--
(-0.52796,2.10759)--(-0.59815,2.07669)--(-0.66775,2.04450)--(-0.73675,2.01102)--
(-0.80512,1.97628)--(-0.87283,1.94028)--(-0.93986,1.90303)--(-1.00620,1.86455)--
(-1.07181,1.82485)--(-1.13668,1.78395)--(-1.20078,1.74185)--(-1.26410,1.69858)--
(-1.32660,1.65414)--(-1.38827,1.60856)--(-1.44909,1.56184)--(-1.50903,1.51401)--
(-1.56808,1.46508)--(-1.62622,1.41507)--(-1.68342,1.36399)--(-1.73967,1.31186)--
(-1.79495,1.25871)--(-1.84923,1.20454)--(-1.90250,1.14937)--(-1.95475,1.09323)--
(-2.00595,1.03614)--(-2.00595,1.03614)--(-2.02026,0.96165)--(-2.03321,0.88692)--
(-2.04479,0.81196)--(-2.05500,0.73681)--(-2.06383,0.66147)--(-2.07129,0.58599)--
(-2.07736,0.51039)--(-2.08206,0.43469)--(-2.08536,0.35891)--(-2.08729,0.28309)--
(-2.08782,0.20724)--(-2.08697,0.13140)--(-2.08474,0.05559) --cycle;
  \fill[accent] (1.10919,-1.70583) circle (.049);
  \fill[accent] (-2.00595,1.03614) circle (.049);
  \fill[accent] (2.06217,0.21582) circle (.049);
  \fill[accent] (-1.96922,-0.76929) circle (.049);
  \fill[accent] (1.52160,1.47497) circle (.049);
  \fill[accent] (-0.68558,-2.03941) circle (.049);
  \fill[accent] (-0.52796,2.10759) circle (.049);
  \draw[ink,thin] (-1.07985,1.81987) circle (.155);
  \draw[ink,thin] (-1.07985,1.81987) -- ++(-.56,.50) node[left] {$q$};
  \node[sea] at (.08,.12) {$F$};
  \node[quiet,font=\scriptsize\sffamily] at (.08,-.21) {162 sides};
 \end{scope}
 \begin{scope}[shift={(7.05,.38)}]
  \begin{scope}
   \clip (0,0) rectangle (6.7,3.84);
   \filldraw[sea!9,draw=sea,line width=.8pt] (-0.27200,1.16279)--(-0.25604,1.16970)--(1.08344,1.75000)--(5.12300,1.75000)--
(9.42168,1.17400)--(9.61175,1.12387) --(7,-1)--(-1,-1)--cycle;
   \draw[accent,line width=.98pt] (0.03000,0.71273)--(0.09640,0.78906)--(0.16280,0.86381)--(0.22920,0.93698)--
(0.29560,1.00857)--(0.36200,1.07858)--(0.42840,1.14702)--(0.49480,1.21389)--
(0.56120,1.27919)--(0.62760,1.34292)--(0.69400,1.40509)--(0.76040,1.46570)--
(0.82680,1.52474)--(0.89320,1.58223)--(0.95960,1.63816)--(1.02600,1.69254)--
(1.09240,1.74537)--(1.15880,1.79664)--(1.22520,1.84637)--(1.29160,1.89455)--
(1.35800,1.94118)--(1.42440,1.98627)--(1.49080,2.02982)--(1.55720,2.07182)--
(1.62360,2.11229)--(1.69000,2.15121)--(1.75640,2.18860)--(1.82280,2.22446)--
(1.88920,2.25878)--(1.95560,2.29157)--(2.02200,2.32282)--(2.08840,2.35255)--
(2.15480,2.38074)--(2.22120,2.40740)--(2.28760,2.43254)--(2.35400,2.45615)--
(2.42040,2.47823)--(2.48680,2.49878)--(2.55320,2.51781)--(2.61960,2.53532)--
(2.68600,2.55130)--(2.75240,2.56576)--(2.81880,2.57869)--(2.88520,2.59010)--
(2.95160,2.59999)--(3.01800,2.60836)--(3.08440,2.61521)--(3.15080,2.62053)--
(3.21720,2.62433)--(3.28360,2.62662)--(3.35000,2.62738)--(3.41640,2.62662)--
(3.48280,2.62433)--(3.54920,2.62053)--(3.61560,2.61521)--(3.68200,2.60836)--
(3.74840,2.59999)--(3.81480,2.59010)--(3.88120,2.57869)--(3.94760,2.56576)--
(4.01400,2.55130)--(4.08040,2.53532)--(4.14680,2.51781)--(4.21320,2.49878)--
(4.27960,2.47823)--(4.34600,2.45615)--(4.41240,2.43254)--(4.47880,2.40740)--
(4.54520,2.38074)--(4.61160,2.35255)--(4.67800,2.32282)--(4.74440,2.29157)--
(4.81080,2.25878)--(4.87720,2.22446)--(4.94360,2.18860)--(5.01000,2.15121)--
(5.07640,2.11229)--(5.14280,2.07182)--(5.20920,2.02982)--(5.27560,1.98627)--
(5.34200,1.94118)--(5.40840,1.89455)--(5.47480,1.84637)--(5.54120,1.79664)--
(5.60760,1.74537)--(5.67400,1.69254)--(5.74040,1.63816)--(5.80680,1.58223)--
(5.87320,1.52474)--(5.93960,1.46570)--(6.00600,1.40509)--(6.07240,1.34292)--
(6.13880,1.27919)--(6.20520,1.21389)--(6.27160,1.14702)--(6.33800,1.07858)--
(6.40440,1.00857)--(6.47080,0.93698)--(6.53720,0.86381)--(6.60360,0.78906)--
(6.67000,0.71273);
  \end{scope}
  \draw[ink!30] (0,0) rectangle (6.7,3.84);
  \draw[ink,thin,<->] (3.35,1.75)--(3.35,2.628);
  \node[ink,anchor=west,font=\scriptsize\sffamily,fill=white,inner sep=1pt] at (3.47,2.14) {$0.00636$};
  \fill[accent] (3.35000,2.62738) circle (.045) node[above] {$q$};
  \node[sea] at (3.35,1.35) {side 133};
  \node[accent] at (1.21,2.89) {unit arc};
  \draw[ink,thin,|-|] (.40,.40)--(1.40,.40);
  \node[ink,anchor=west,font=\scriptsize\sffamily] at (1.44,.40) {$0.05$};
  \draw[ink,thin,|-|] (6.31,.23)--(6.31,.92);
  \node[ink,anchor=east,font=\scriptsize\sffamily] at (6.18,.57) {$0.005$};
 \end{scope}
 \node[ink] at (3.12,-.3) {\textbf{(a)} A placement of all seven cusps};
 \node[ink] at (10.4,-.3) {\textbf{(b)} Distance normal to one side};
\end{tikzpicture}
\caption{A seven-arc body and the polygon $F$. In the displayed placement
all seven cusps (dots) are interior, but the arc reaches $q$ outside
side 133 (indices start at zero). The detail enlarges the normal scale
by a factor of $6.9$ relative to the tangential scale. This picture
illustrates one placement. The area certificate excludes \emph{all}
placements of the fifteen-point test.}
\label{fig:midarc}
\end{figure}

%% file: sec_verify.tex
\section{Verification and access to the evidence}\label{sec:verify}

\subsection{Proofs checked in Lean}

\begin{proof}[Proof of Theorem~\ref{thm:lean}]
For (1) the archived \proofref{Solution.lean}{formal proof} constructs
the polygon, proves containment up to isometry of every set of diameter
at most one, and bounds the area of the polygon itself.
For (2) the corresponding statements are in
\proofref{Extension4854/UAudit.lean}{the extension audit} and
\proofref{Extension4854/UConclusion.lean}{its Euclidean version}.
Here $4{,}854$ counts the input inequalities. The proof needs no assertion
that every row gives a distinct exposed edge.

For (3), complete a nonempty input to a body of width one as in
Section~\ref{sec:upper}, then choose its image $B\subset C$.
For $s\ge0$ subadditivity gives
$h_B(-t)\le h_B(-t-sd)+s h_B(d)$.
Since $h_B(m)+h_B(-m)=\|m\|$, it follows that
\[
 h_B(t+sd)\le\|t+sd\|-\|t\|+h_B(t)+s h_B(d).
\]
The same image works for every $s$. The intersection is convex, which
proves (3). The \proofref{Extension4854/UContact82.lean}{formal proof}
also treats the empty set.
\end{proof}

The recorded runs use Lean and mathlib 4.33.1. The
\href{\repository/actions/runs/51877368216}{first run} includes 48
local modules. The
\href{\repository/actions/runs/52498687474}{extended run} includes
111 local modules in total. The archived audits report only the usual
axioms of propositional extensionality, classical choice and quotient
soundness, with no use of \code{sorry} or \code{native\_decide}.
The separate \code{leanchecker} replay covers the local modules against
the pinned library.

\subsection{What the remaining computations establish}

For Theorem~\ref{thm:twosided}, the
\proofref{Bounds.lean}{combined Lean statement} makes its hypotheses
explicit. The formalized upper estimates concern the convexity and
area of both rational polygons, together with a reduction for the
strengthened directions. Finding the common placement and justifying the
other rounded rows still use Section~\ref{sec:upper} and the linked
proofs. In the lower estimate the checked parts include admissibility
of the 24 tests, angular reductions, coverage by the first twelve root
boxes, tree induction and two explicit sign-polynomial checks.
The geometric construction of the coefficients and verification of
the complete collection of leaves are external to Lean.

Table~\ref{tab:repro} and the \proofref{ARCHIVE.md}{reproduction guide}
locate the checks for each claim. The
\href{\repository/actions/runs/53087973586}{component checks} and
\href{\repository/actions/runs/53089058303}{release checks} refer to
the same commit. The two upper calculations share the geometric
reductions. Their interval and area calculations are implemented
separately. The two lower traversals also share the test bodies and
the analytic estimates. Independent arithmetic checks can reveal
an implementation error even when they cannot detect an error in
a common mathematical premise.

\begin{table}[tb]
\centering
\caption{Where the evidence is located. The first three rows belong to
the fixed public archive~\cite{PhainonRepo2026}. The last three identify
supplements accompanying this manuscript.}
\label{tab:repro}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}p{.25\linewidth}p{.30\linewidth}p{.39\linewidth}@{}}
\toprule
Result & Entry point & What to compare \\
\midrule
Theorem~\ref{thm:lean} &
\proofref{BASE499.md}{Base proof} and \proofref{EXTENSION.md}{extension}
& Unconditional statements and axiom audits \\[4pt]
Upper endpoint &
\proofdir{Upper218}{Upper218}, \proofdir{UpperReview}{UpperReview}
& Directed bounds for simultaneous cuts and Table~\ref{tab:upper-polys}\\[4pt]
Lower endpoint &
\proofdir{Lower850}{Lower850} and the \archivepage
& Both traversals give $N$ with no open leaves\\[4pt]
Theorem~\ref{thm:hex-barrier} &
H, \code{verify.py} & $375{,}121$ leaves and the numerator in \eqref{eq:hex-barrier}\\[4pt]
Proposition~\ref{prop:retained} &
V, \code{replay.py} & Test coordinates, pose cells and retained areas\\[4pt]
Lossless representation &
P, \code{codec.py} & Length and SHA-256 for each of the original 143 files\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Reproducing the numerical bounds.}
From a clean checkout of the
\href{\repository/tree/\archcommit}{fixed revision}, the two upper
entry points are
\begin{quote}\small\ttfamily
python3 -B -I -S Upper218/review33.py --parents --rebuild\\
python3 -B -I -S UpperReview/checkCompanion33.py --replay
\end{quote}
The full lower input is the asset \code{lebesgue-lower-0838850.zip}
from the \archivepage, distinct from GitHub's source archives.
It has $955{,}339{,}450$ bytes and the following SHA-256 digest.
\begin{center}\footnotesize\ttfamily
4f71faa3c640eafa175a6cf0f21239d9da76b8f8524fb5fdc5bab9c4459ab727
\end{center}
The \proofref{ARCHIVE.md}{guide} gives the extraction command and the
complete invocation of \code{run\_linux.py} followed by
\code{check\_lower.py}. The recorded environment was x86-64 Ubuntu 24.04
with Python and Clang. Allow 24 GiB of free storage for the input,
expanded files and working data. The launcher builds the four integer
kernels locally and enables checks for signed overflow, shifts,
division by zero and array bounds. Compare mathematical outputs and
file digests. Run timestamps in newly produced receipts will differ.

\paragraph{Data and software.}
The archive includes proofs and attribution notices. H and V contain
instructions and manifests. P supplies Table~\ref{tab:storage}'s
measurements and a decoder. Restore the optional compact ZIP with
\begin{quote}\small\ttfamily
python3 -B -I -S P/codec.py restore Lebesgue-lower-LBC1.zip restored
\end{quote}
The verifiers do not depend on floating-point search or plotting.

\paragraph{AI assistance.}
The author used AI assistants (Astra, Sol, Terra and Antigravity) in
developing the search procedures, constructing and testing certificates,
writing Lean proofs, and drafting and revising the manuscript. The
author is responsible for the claims, their scope and the submitted
materials.

%% file: app_four.tex
\section{A covering criterion for at most four points}\label{app:four}

The following elementary reduction separates small point sets from the
continuous tests in Section~\ref{sec:nonhex}. Each of the three figures
may be placed independently. The third figure must be placed as one set.

\begin{proposition}[Three test figures]\label{prop:fourpoint}
Suppose the convex set $C\subseteq\R^2$ contains an isometric copy of
each of the three figures in Figure~\ref{fig:fourpoint}. We use the following numbering.
\begin{enumerate}
  \item the closed disk $\overline{B}(0, 1/2)$ of diameter~$1$,
  \item a closed rectangle of length~$1$ and height~$2/25$,
  \item the union $\{A, B\} \cup \Gamma_+([0,\pi/3]) \cup \Gamma_-([\beta_0, \pi/3])$, where $A = (-1/2, 0)$, $B = (1/2, 0)$, $\beta_0 = 2\arctan(1/25)$, and
  \[
    \Gamma_+(a) = A + (\cos a, -\sin a),
    \qquad
    \Gamma_-(b) = B + (-\cos b, -\sin b).
  \]
\end{enumerate}
Then $C$ covers an isometric copy of every planar set $X \subseteq \R^2$ with $\#X \le 4$ and $\diam(X) \le 1$.
\end{proposition}

\begin{proof}
For $X=\varnothing$ or $\diam(X) = 0$ the claim is immediate. Otherwise scale $X$ to $\diam(X) = 1$ (since $C$ is convex, shrinking back toward any image point preserves containment). Call a pair of points at distance~$1$ a \emph{diameter edge}.

\emph{Eliminating isolated points.}
If a point $x \in X$ belongs to no diameter edge, choose an endpoint $y$ of an existing diameter edge and push $x$ outward along the ray $\overrightarrow{yx}$ until it first reaches distance~$1$ from some other point of~$X$. This preserves all existing diameter edges and enlarges $\conv(X)$ (if the pushed point coincides with another point, $\#X$ decreases). Repeating at most twice eliminates all isolated points. If $\#X \le 2$, the disk~(1) suffices. If $\#X = 3$, at least one point is adjacent to the other two.

\emph{Common-endpoint star.}
Suppose some point $p \in X$ lies at distance~$1$ from every other point of~$X$. The rays from~$p$ to $X \setminus \{p\}$ make pairwise angles at most $\pi/3$ (otherwise two points would lie at distance $> 1$), and choosing one ray as angle zero puts all the angles in $[-\pi/3,\pi/3]$. Their two extremes are also at most $\pi/3$ apart. Hence all of $X \setminus \{p\}$ lies on a circular arc of radius~$1$ and angular span at most $\pi/3$ centered at~$p$. Placing $p$ at~$A$ embeds $X$ into $\{A\} \cup \Gamma_+([0,\pi/3])$, covered by~(3). For four vertices without isolated vertices, the absence of disjoint edges forces a star. Indeed, given edges $12,13$, vertex $4$ can only be joined to $1$. Edge $23$ would be disjoint from $14$.

\emph{Two disjoint diameter edges.}
Otherwise, after translation we may write $X = \{\pm u/2,\, M \pm v/2\}$ with $\|u\| = \|v\| = 1$. If $M = 0$, then $X \subset \overline{B}(0,1/2)$, covered by~(1). If $M \ne 0$, consider the bounded closed interval
\[
  I \;=\; \bigl\{s \ge 0 : \|s M + i u/2 + j v/2\| \le 1 \text{ for all } i,j \in \{-1,1\}\bigr\},
\]
which contains $[0,1]$. At its right endpoint $s_* \ge 1$, at least one cross-pair attains distance~$1$, giving a $3$-edge diameter chain. If $O \in O(2)$ and $T_1 \in \R^2$ place the $s = s_*$ configuration inside~$C$, and $T_0 \in \R^2$ places the disk $\overline{B}(0,1/2)$ inside~$C$ (so $O(\{\pm u/2, \pm v/2\}) + T_0 \subset C$ with the \emph{same} orthogonal matrix~$O$), then by convexity the interpolated translation $T = (1 - 1/s_*) T_0 + (1/s_*) T_1$ places $O(X) + T$ inside~$C$.

\emph{Three-edge unit chain.}
It remains to cover a chain with cross-diameter $AB$ and two unit edges $AP, BQ$ ($P,Q$ satisfy $\|B-P\|, \|A-Q\| \le 1$). Thus the inward angles $a = \angle BAP$ and $b = \angle ABQ$ lie in $[0, \pi/3]$. If $P$ and $Q$ lay on strictly opposite sides of line~$AB$ with $a,b > 0$, direct calculation gives
\[
  \|P - Q\|^2 - 1 \;=\; 8\sin(a/2)\sin(b/2)\cos\bigl((a - b)/2\bigr) \;>\; 0,
\]
contradicting $\diam(X) \le 1$. Hence $P, Q$ lie on the same side of~$AB$. After reflecting and swapping $A \leftrightarrow B$ if needed, we may assume both branches point downward with $0 \le a \le b \le \pi/3$. If $b \ge \beta_0$, then $P \in \Gamma_+([0,\pi/3])$ and $Q \in \Gamma_-([\beta_0,\pi/3])$, covered by~(3). If $b < \beta_0$, then all four points lie in a closed rectangle of width~$1$ and height $\sin\beta_0 = 25/313 < 2/25$, covered by~(2).
\end{proof}

\input{figures/fig_fourpoint}

\paragraph{Application.}
For a polygon $P$ containing zero in its interior, let $\lambda_P(X)$
be the least $s\ge0$ such that $sP$ contains a congruent copy of $X$.
In the example of Appendix~\ref{app:experiments}, let $V$ be the convex
hull of the 43 listed vertices, and let $E$ be the three vertices of
a unit equilateral triangle. The check in Supplement~V
(\code{FOUR.zh.md} and \code{results/quartet.json}) gives
\[
   1+2.67\times10^{-17}<\lambda_V(E)<1+2.68\times10^{-17}.
\]
At the same scale the disk and rectangle fit, and the arc test is
verified at the optimal triangle placement. After the substitution
$t=\tan(a/2)$ the two arcs have coordinates
$(\pm(1-3t^2),-4t)/(2(1+t^2))$. Each side test reduces to the sign of
a quadratic on a closed interval. Eight subintervals on each arc and
the three Bernstein coefficients on each subinterval suffice, allowing
zeros at contacts. Hence
\[
 \max_{\#X\le4,\ \diam X\le1}\lambda_V(X)=\lambda_V(E).
\]
The value is attained by $E$ and also by $E$ together with any one
point in its convex hull. A five-point example in Supplement~V
(\code{slim5} in \code{killers.json}) has $\lambda_V>1.00001826$.
In particular five points are necessary and sufficient for a scaling
excess above $10^{-5}$ in this example.

%% file: figures/fig_fourpoint.tex
\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\footnotesize\sffamily]
  % (a) Unit-diameter disk
  \begin{scope}[xshift=0cm,yshift=0cm]
    \fill[sea!12] (0,0) circle (1.05cm);
    \draw[sea,thick] (0,0) circle (1.05cm);
    \draw[ink!70,<->] (-1.05,0) -- (1.05,0);
    \node[fill=white,inner sep=1.5pt,font=\scriptsize] at (0,0) {$1$};
    \node[anchor=north,color=ink,font=\footnotesize\bfseries] at (0,-1.32) {(1) Closed disk $\overline B(0,\tfrac12)$};
  \end{scope}

  % (b) 1 x (2/25) rectangle (drawn at true aspect ratio)
  \begin{scope}[xshift=4.3cm,yshift=0cm]
    \fill[sea!12] (-1.35,-0.108) rectangle (1.35,0.108);
    \draw[sea,thick] (-1.35,-0.108) rectangle (1.35,0.108);
    \draw[ink!70,<->] (-1.35,0.42) -- (1.35,0.42) node[midway,above,font=\scriptsize] {$1$};
    \draw[ink!70,<->] (1.55,-0.108) -- (1.55,0.108) node[midway,right,font=\scriptsize] {$\tfrac{2}{25}$};
    \node[anchor=north,color=ink,font=\footnotesize\bfseries] at (0,-1.32) {(2) Rectangle $1 \times \tfrac{2}{25}$};
  \end{scope}

  % (c) Twin-arc union A, B, Gamma_+, Gamma_-
  \begin{scope}[xshift=9.6cm,yshift=0.82cm,scale=2.05]
    \coordinate (A) at (-0.5,0);
    \coordinate (B) at (0.5,0);
    % Dashed segment AB
    \draw[ink!45,dashed] (A) -- (B);
    % Arc Gamma_+ centered at A, radius 1, angle 0 down to -60 deg
    \draw[sea,very thick] ($(A)+(0:1)$) arc (0:-60:1);
    % Arc Gamma_- centered at B, radius 1, angle 180+beta0 up to 240 deg
    \draw[accent,very thick] ($(B)+(184.58122:1)$) arc (184.58122:240:1);
    % Reference radii
    \draw[sea!50,thin,dashed] (A) -- ($(A)+(-60:1)$);
    \draw[accent!50,thin,dashed] (B) -- ($(B)+(240:1)$);
    % Points A and B
    \fill[ink] (A) circle (0.028) node[above left,font=\scriptsize] {$A(-\tfrac12,0)$};
    \fill[ink] (B) circle (0.028) node[above right,font=\scriptsize] {$B(\tfrac12,0)$};
    % Labels for arcs
    \node[color=sea,font=\scriptsize\bfseries] at (0.48,-0.50) {$\Gamma_+$};
    \node[color=accent,font=\scriptsize\bfseries] at (-0.49,-0.50) {$\Gamma_-$};
    \node[color=ink!75,font=\scriptsize] at (0,0.40) {$\beta_0 = 2\arctan(1/25)$};
  \end{scope}
  \node[anchor=north,color=ink,font=\footnotesize\bfseries] at (9.6,-1.32) {(3) Twin-arc union $\{A,B\}\cup\Gamma_+\cup\Gamma_-$};
\end{tikzpicture}
\caption{The three tests in Proposition~\ref{prop:fourpoint}. Each may be placed
independently. The dashed lines in (3) indicate radii. The short gap
near $A$ is determined by the cutoff angle $\beta_0$.}
\label{fig:fourpoint}
\end{figure}

%% file: app_experiments.tex
\section{What a fixed polygon costs}\label{app:experiments}

We record how the example of Section~\ref{sec:nonhex} arose. These
experiments concern particular polygons, with each test allowed its own
translation, rotation and reflection. Files cited here are in Supplement~V.
All numerical search steps precede the exact tests.

\subsection{The starting polygon}

In an alternating search, removing a test before optimizing its placement
allows edges that it supported to recede. The resulting candidate is
given in \code{input/candidate\_bidir\_v2.json}. Let $V$ denote the
convex hull of the $43$ listed vertices, read as terminating decimals.
The listed half-planes define a slightly different polygon. We use the
vertex convention throughout this appendix. Its area is
$0.84347565356796386086\ldots$, its inradius exceeds $0.500233$ and its
minimum width exceeds $1.004517$.

Of the $24$ tests of Section~\ref{sec:lower}, $22$ pass. The exceptions
are the continuous $R_3$ and $R_{11}$, with
\[
  1.00013033904 < \lambda_V(R_3)<1.00013033906,\qquad
  1.00000462519 < \lambda_V(R_{11})<1.00000462522 .
\]
The second failure illustrates the cost of angular sampling.
For a fixed rotation, containment after translations $t$ is the system
$n_i\cdot t\le s b_i-h_{OS}(n_i)$. A nonnegative linear combination
whose normals sum to zero eliminates $t$. Extreme such combinations
use at most three normals in the plane, by linear dependence. On each
support branch of a Reuleaux polygon the result is a constant plus a
linear combination of sine and cosine. The angular certificates use
lower estimates on closed arcs and matching feasible poses for upper
estimates. The case list and margins appear in \code{TRIALS.zh.md}.
Of the $1{,}843$ hexagon tests, only test 491 fails.

\subsection{Independent rotations and joint obstructions}

The tests in Table~\ref{tab:joint} are finite inner point sets of
symmetric constant-width bodies. They were chosen to constrain different
sides of $V$. The numbers in the last column apply to any convex set
retaining $V$ and containing one copy of each listed test. All pairwise
distances within each finite set have been checked.

\begin{table}[htbp]
\centering
\caption{Lower estimates for $M_V$, with decimal endpoints rounded
down. The sets of points are specified by the indicated data files.}
\label{tab:joint}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Data file & Tests & Points & Strict lower bound \\
\midrule
\code{brief.json}  & 30  & $1{,}187$ & $0.8440743074020029$\\
\code{strong.json} & 42  & $1{,}559$ & $0.8440850050119009$\\
\code{crest.json}  & 154 & $7{,}517$ & $0.8441501014035784$\\
\bottomrule
\end{tabular}
\end{table}

Here is how the angular quantifiers in the calculation are handled.
Symmetry removes the reflection choice for these tests. Each of the
two semicircles is parametrized on $-1\le t\le1$ by
\[
 \pm\left(\frac{1-t^2}{1+t^2},\frac{2t}{1+t^2}\right).
\]
The verifier first partitions the circle of each test. Intervals
closed by a single test use Lemma~\ref{lem:mixed} on that interval.
A joint estimate can mention only a subset of the tests. On each
subinterval the marked points and weights are fixed. The estimate for
a test is minimized over its subintervals, while its demand on each
edge is bounded by the maximum weight on that edge. The sum of these
maxima over tests must be at most one on every edge. Thus the separate
choices remain valid for every tuple of rotations.

When a new test is introduced into the tree all its remaining intervals
must occur as children. Splitting an interval uses two closed children
with the splitting point in common. A leaf must be contained in the
domain of the estimate it cites. This verifies the product of the
remaining angular domains. For the $154$-test case there are
$2{,}886$ joint estimates. The checks in \code{branch.py} and
\code{volume.py} are summarized in \code{results/linked.json} and
\code{results/volume.json}. A separate construction for this family gives
$M_V<0.84416880834817863850838$.

The size of the family matters. In the initial collection of $158$
continuous challenges, any three fit with $V$ in a convex extension
of area below $0.844070$. This follows by listing the feasible placements
in eight outer polygons and checking that no three tests exclude all
eight. After the collection was enlarged to $163$, a common extension
below the same threshold is certified for each of the $13{,}203$ pairs.
Different selections may use different extensions.

\subsection{Allowing one vertex to move}

We next kept $42$ of the $43$ original vertices and released vertex 24,
using zero-based indices. One intermediate $118$-gon of area below
$0.843997322$ passed the first $158$ continuous challenges but failed
two further seven-point tests. The later $162$-gon $F$ passed a
collection of $161$ continuous challenges and $51$ additional finite
tests. See \code{RELEASE.zh.md} for the placement lists and
\code{PAIR.zh.md} for the four further tests, including the one in
Table~\ref{tab:channel}. Proposition~\ref{prop:retained} rules out
retaining this particular $F$ at the stated area. It leaves open other
ways to move a vertex or to redesign the boundary.